%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage{graphicx}
\input{publication-style.tex}
\input{metadata.tex}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},pdfsubject={Version \ReleaseVersion},pdfkeywords={\PaperKeywords},pdflang={en}}

\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\BH}{\operatorname{BH}}
\iftutex\AtBeginDocument{\renewcommand{\setminus}{\smallsetminus}}\fi

\title[\ShortPaperTitle]{\PaperTitle}
\author{\PaperAuthor}
\thanks{\PaperAuthorNote}
\ifx\PaperDate\PaperEmpty\date{}\else\date{\PaperDate}\fi

\begin{document}

\begin{abstract}
How fast does the number of labelled Hadamard matrices of order $n$ grow? We prove that it is at most $\exp(O(n^2/\log n))$ for $n \ge 2$. More generally, for $K \ge 1$ and $1 \le t \le n$, every symmetric $t \times t$ integer matrix $G$ with diagonal entries $G_{ii} \le K^2 n$ is the Gram matrix $AA^{\mathsf T}$ of at most $\exp(O(n^2/\log n))$ integer $t \times n$ matrices $A$, with implied constant depending only on $K$. For sufficiently small fixed $c > 0$ and all sufficiently large $n$ divisible by four, $t \times n$ sign matrices with orthogonal rows attain this exponent at $t = \lfloor c n / \log n \rfloor$. A greedy rule on lattice determinants selects rows at doubling scales; outside a small set recorded in full, each row is encoded by position in a catalogue from the preceding or final scale. The reverse Minkowski theorem of Regev and Stephens-Davidowitz and a lattice-point count adapted from Letwin, Reis, and Rothvoss bound the catalogue lengths. The main bounds and listing theorem are formally verified in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

A \emph{sign matrix} has all its entries in $\{-\nobreak1,1\}$. A \emph{Hadamard matrix} of order $n$ is an $n\times n$ sign matrix $H$ with orthogonal rows, $HH^{\mathsf T}=nI_n$. These matrices are the equality cases of Hadamard's determinant inequality for sign matrices~\cite[\mbox{\S\S~4--5, pp.~242--243}]{Hadamard1893}, and for $n\ge3$ they exist only if $4\mid n$~\cite[\mbox{p.~245}]{Hadamard1893}. Let $H(n)$ count the \emph{labelled} Hadamard matrices of order $n$: matrices that differ in an entry count separately. How fast does $H(n)$ grow?

For an absolute constant $C>0$, the number of labelled Hadamard matrices satisfies
\[
 \log\max(1,H(n))\le C\,\frac{n^2}{\log(3n)}\qquad(n\ge2).
\]
This is the square case of Theorem~\ref{thm:hadamard-multiscale-count}. Throughout, $\log$ denotes the natural logarithm. Two square Hadamard matrices are equivalent here if one can be obtained from the other by signed row and column permutations and transposition. Each class has at most $2^{2n+1}(n!)^2$ matrices, so when $H(n)>0$ taking classes changes its logarithm by at most $O(n\log n)$.

The \emph{Gram matrix} of $A$ is $AA^{\mathsf T}$, the matrix of inner products of its rows. An integer matrix with Gram $G$ is a \emph{realization} of $G$. Theorem~\ref{thm:hadamard-multiscale-count} bounds the logarithm of the number of $t\times n$ realizations, capped below at one before taking the logarithm, by $O_K(n^2/\log(3n))$ for $1\le t\le n$ under the \emph{per-row cap} $G_{ii}\le K^2n$. The Hadamard matrices of order $n$ are the sign realizations of $nI_n$.

Choosing the rows in order gives the upper bound $H(n)\le2^{n(n+1)/2}$. Once $j$ rows are fixed, the next row lies in an orthogonal complement of dimension $n-j$. A subspace of dimension $d$ contains at most $2^d$ sign vectors because some $d$ coordinate projections give an injective map on it~\cite[\mbox{proof of Proposition~2.2}]{Odlyzko1988}. Ferber, Jain, and Zhao~\cite[\mbox{Theorem~1.2}]{FerberJainZhao2022} lowered the bound to $2^{(1/2-c)n^2}$ for an absolute $c>0$ and all sufficiently large multiples of four. They conjectured $H(n)=2^{O(n\log n)}$~\cite[\mbox{Conjecture~1.3}]{FerberJainZhao2022}. The block construction used for doubling appears in Georgiou, Kotsireas, and Koukouvinos~\cite[\mbox{Theorem~1}]{GeorgiouKotsireasKoukouvinos2007}. Stepaniants's count of labelled doublings gives $H(2m)\ge(2m-\nobreak1)!!\,H(m)^2$~\cite[\mbox{Lemma~1, Eq.~(2)}]{Stepaniants2026}, which implies $H(2m)\ge m!\,H(m)^2$. Iterating this factorial bound along powers of two yields $H(2^k)\ge 2^{2^k(k-1)(k-2)/8}$ for $k\ge2$ and refutes Conjecture~1.3~\cite[\mbox{Theorem~1, Eq.~(4)}]{Stepaniants2026}; Stepaniants also proved both the factorial bound and the refutation in Lean~\cite[\nolinkurl{factorial_doubling} and \nolinkurl{not_countingConjecture}]{Stepaniants2026Lean}. Section~\ref{sec:open-question} notes that summing Stirling's estimate directly raises the leading constant from $1/8$ to $1/4$ and states the remaining gap.

Two families show where the general exponent is attained. Proposition~\ref{prop:gram-sharpness-block}(1) gives a singular Gram with at least $2^{c_0 n^2/\log n}$ square sign realizations for an absolute constant $c_0>0$. The \emph{partial Hadamard matrices}~\cite[\mbox{\S~1}]{deLauneyLevin2010} are the $t\times n$ sign realizations of $nI_t$, of \emph{height} $t$. Write $\mathcal H(t,n)$ for their set and $H(t,n)$ for its size. Theorem~\ref{thm:partial-hadamard-count}(2) attains the rate at heights of order $n/\log n$ along multiples of four. The partial Hadamard upper bound in Theorem~\ref{thm:partial-hadamard-count}(3) follows by substituting $G=nI_t$ into Theorem~\ref{thm:hadamard-multiscale-count}, since the sign matrices form a subset of the integer realizations.

The proof of Theorem~\ref{thm:hadamard-multiscale-count} encodes a realization by first recording a small set of rows, called anchors, whose Gram inner products fix each remaining row's projection onto their span. In the orthogonal complement $W$ of the anchors, let $U$ be the largest rational subspace minimizing the \emph{determinant potential} $\log\det\Lambda(U)-\dim(U)\log R$ at scale $R>1$, where $\Lambda(U)=\Z^n\cap U$ and $\det$ denotes covolume. This minimizer is the step at slope $\log R$ in the lattice Harder--Narasimhan filtration~\cite{Stuhler1976} (see~\cite[\mbox{Lemma~1.3.7}]{HarderNarasimhan1975},~\cite[\mbox{\S~2.4}]{RegevStephensDavidowitz2024}). Adding a row can shrink $U$ and raise the minimum potential, defining its rank drop and potential rise. Once every remaining row has small rank drop and small potential rise, the anchor set is terminal and determines short catalogues for all remaining rows. The component in $W\cap U^\perp$ lies in a ball and a translate of an $R$-weakly stable quotient lattice, counted in $O_K(n\log(3R)/R)$ nats by Corollary~\ref{cor:ball-rate} (adapting Letwin, Reis, and Rothvoss~\cite[\mbox{Theorem~1.1 and proof of Lemma~4.3}]{LetwinReisRothvoss2026}). Meanwhile, its component in $U$, scaled by $R$, lies in a small-rank, small-covolume sublattice of the scaled dual of $\Lambda(U)$. Dual coarea, reverse Minkowski~\cite[\mbox{Theorem~1.2}]{RegevStephensDavidowitz2024}, Banaszczyk's Gaussian tail bound~\cite[\mbox{Lemma~1.5(ii)}]{Banaszczyk1993} (as in~\cite[\mbox{Lemma~2.1}]{RegevStephensDavidowitz2024}), and Proposition~\ref{prop:ball-binomial-count} bound the short vectors generating that sublattice's real span and hence the number of choices in $U$.

At a single scale $R=(\log(3+n))^2$, the potential ranges over $[-n\log R,0]$, so rises of order $\log n$ allow $O(n\log\log n/\log n)$ anchors and leave an extra $\log\log n$ factor. To remove it, Theorem~\ref{thm:hadamard-multiscale-count} carries anchors forward across doubling scales $R_j=2^{j+1}$ up to $R_T\ge(\log(3n))^2$, recording in full only the rare rank jumps and the $O(n/\log n)$ stage-zero anchors. At each later stage $j\ge1$, the potential-rise threshold increases by a geometrically decaying increment, so each determinant jump crosses that gap between scales $R_{j-1}$ and $R_j$ while still belonging to the preceding stage's terminal catalogue. Because potential rises are nondecreasing in $\log R$ and their pairwise differences telescope along the anchor chain to at most $n\log 2$, stage~$j$ has $O(n 2^{j/2}/\log n)$ determinant jumps, each costing $O_K(n(1+j)2^{-j})$ nats from the preceding catalogue; the geometric series converges to $O_K(n^2/\log(3n))$ nats in total.

For the lower bound in Theorem~\ref{thm:partial-hadamard-count}(2), Lemma~\ref{lem:stopped-process-survival} grows a random partial Hadamard matrix row by row from the all-ones row, stopping if a prefix fails either of two column conditions. Extending Lin's Fourier representation~\cite[\mbox{Lemmas~3.1, 4.1, 4.2 and Propositions~7.1, 7.2}]{Lin2026} from heights $t=O(\sqrt{n/\log n})$ up to $t\le c_*n/\log n$ for small fixed $c_*>0$, Lemma~\ref{lem:good-extension-count} gives uniform lower counts and subgaussian moment bounds for orthogonal sign extensions of every good prefix. Survival with probability at least $1/2$ and the $2^n$ choices of first row via column sign changes yield the claimed lower bound.

We also establish three extensions and an exact enumeration algorithm. Under a weaker trace cap $0\le\tr G\le K^2n^2$, a single-scale proof in Theorem~\ref{thm:integer-gram-subquadratic} gives a log bound of order $n^2(\log\log n)^2/\log n$ (attained in Proposition~\ref{prop:gram-sharpness-block}(2)). By embedding $\Z[\zeta_q]$ into an integer lattice via the trace form, Theorem~\ref{thm:butson-cyclotomic-count} transfers the rate $O_{q,K}(n^2/\log(3n))$ to cyclotomic Grams and Butson Hadamard matrices~\cite{Butson1962} ($HH^*=nI_n$ over $q$-th roots of unity~\cite[\mbox{\S~1}]{LampioOstergardSzollosi2020}), and Section~\ref{subsec:butson} deduces the same rate for weighing matrices, conference matrices, and point-labelled symmetric designs. Finally, combining fraction-free Bareiss pivots~\cite{Bareiss1966} with coordinate backtracking, Theorem~\ref{thm:listing} lists all realizations over a chosen alphabet and entry bound in polynomial space and time within a polynomial factor of the corresponding counting rate, plus a separate charge for a finite entry bound.

Section~\ref{sec:lattice-points} proves the lattice-point estimates used in Section~\ref{sec:gram-counts}. Section~\ref{sec:sharpness} proves the sharpness bounds, Section~\ref{sec:listing} proves the listing theorem, and Section~\ref{sec:open-question} returns to the square Hadamard count.

\section{Counting points in a single lattice translate}
\label{sec:lattice-points}

For $c\in\R^n$ and $r\ge0$, write $\mathcal{B}(c,r):=\{x\in\R^n:\nobreak\|x-\nobreak c\|_2\le r\}$ for the closed Euclidean ball with centre $c$ and radius $r$. For a discrete lattice $\Lambda \subset \R^n$, write $\det(\Lambda)$ for the covolume of $\Lambda$, the volume of a fundamental domain of $\Lambda$ inside $\operatorname{span}(\Lambda)$, and $\Lambda^* := \{y \in\nobreak \operatorname{span}(\Lambda) :\nobreak y \cdot\nobreak v \in\nobreak \Z\;\forall v \in\nobreak \Lambda\}$ for its dual lattice inside $\operatorname{span}(\Lambda)$.

\begin{definition}[$D$-weakly stable lattice]
\label{def:weak-stability}
For $D > 0$, a discrete lattice $\Lambda \subset \R^n$ is \emph{$D$-weakly stable} if every nonzero sublattice $\Lambda' \subseteq \Lambda$ satisfies $\det(\Lambda')^{1/\rank(\Lambda')} \ge D$. When $D = 1$ we say simply that $\Lambda$ is \emph{weakly stable}; equivalently, $\Lambda$ is $D$-weakly stable if and only if $D^{-1}\Lambda$ is weakly stable. The term \emph{weakly stable} follows~\cite[\mbox{p.~2 and n.~2}]{LetwinReisRothvoss2026}.
\end{definition}

Both lattice-point estimates for the dyadic count use the Hermite approximation of Lemma~\ref{lem:character-approximation}. The binomial bound of Proposition~\ref{prop:ball-binomial-count} controls the length of a list of short vectors in the scaled dual, while the scaled bound, weakened in Corollary~\ref{cor:ball-rate}, counts the possible quotient components of a row in one translate.

\begin{lemma}[Polynomial approximation of $e^{iX}$ for subgaussian $X$]
\label{lem:character-approximation}
Let $v > 0$ and let $\ell \ge 1$ be an integer, and for $\rho > 1$ put
\[
 \eta_\ell(v,\rho) := \frac{e^{v(\rho-1)}\rho^{-\ell}}{1-\rho^{-1}}.
\]
There is a complex polynomial $P_{v,\ell}$ of degree at most $\ell - 1$ such that every real random variable $X$ with $\E[e^{uX}] \le e^{vu^2/2}$ for every $u \in \R$ satisfies, for every $\rho > 1$,
\[
 \E\bigl|e^{iX} - P_{v,\ell}(X)\bigr|^2 \le \eta_\ell(v,\rho).
\]
\end{lemma}

\begin{proof}
Write $F_x(z) = \exp(izx +\nobreak v z^2 / 2) = \sum_{j \ge 0} c_j(x) z^j$, where each $c_j$ is a polynomial in $x$ of degree at most $j$ (explicitly $c_j(x) = (i\sqrt{v})^j \mathrm{He}_j(x/\sqrt{v})/j!$ with $\mathrm{He}_j$ the probabilists' Hermite polynomials, so $P_{v,\ell}$ is a truncated Hermite expansion). For $z = s + i y$, the subgaussian hypothesis yields
\[
 \E|F_X(z)|^2 = e^{v(s^2 - y^2)} \E[e^{-2 y X}] \le e^{v(s^2 - y^2) + 2 v y^2} = e^{v |z|^2}.
\]
Applying Parseval's identity on the circle $|z| = \sqrt{\rho}$ for fixed $x$ and invoking Tonelli's theorem gives
\[
 \sum_{j \ge 0} \rho^j \E|c_j(X)|^2 \le e^{v\rho}.
\]
Set $P_{v,\ell}(x) := e^{-v/2} \sum_{j < \ell} c_j(x)$, a polynomial that depends only on $v$ and $\ell$, not on $X$. Since $e^{-v/2} F_x(1) = e^{ix}$, Cauchy--Schwarz bounds the squared tail by
\[
 |e^{ix} - P_{v,\ell}(x)|^2 \le e^{-v} \Bigl(\sum_{j \ge \ell} \rho^{-j}\Bigr)\Bigl(\sum_{j \ge \ell} \rho^j |c_j(x)|^2\Bigr).
\]
Taking expectations gives $\eta_\ell(v,\rho)$.
\end{proof}

\begin{proposition}[A binomial bound on lattice points in a ball]
\label{prop:ball-binomial-count}
Let $\Lambda \subset \R^n$ be a weakly stable lattice of rank $k$, and let $r \ge 0$. Every closed Euclidean ball of radius $r$ contains at most $2\binom{k + d}{d}$ points of any translate $x + \Lambda$, where $d = \lceil 4\pi e r^2 \rceil$.
Moreover, let $h \ge 1$, $D \ge 1$, $N \ge 0$ and $A_* \ge 0$ be real numbers. If $\Lambda \subset \R^n$ is $D$-weakly stable and has rank at most $h N$, then every closed ball of nonnegative radius $r \le A_* \sqrt{N}$ contains $M$ points of any translate $x + \Lambda$, where
\begin{equation}
\label{eq:ball-log-bound}
 \log \max(1, M) \le \bigl(1 + (8\pi e + 12)A_*^2\bigr)\,\frac{N}{D^2}\log(3 h D^2).
\end{equation}
\end{proposition}

\begin{proof}
Spacing handles radii below $1/2$. For radius $r\ge1/2$, the polynomial approximation uses the variance parameter $v=2\pi e r^2$. The points of the translate index characters that are orthonormal for a strongly log-concave probability measure, and each of these characters lies within squared distance less than $1/2$ of the space of polynomials of degree at most $d$; Bessel's inequality then bounds the number of characters by twice the dimension of that space.

If $\Lambda = \{0\}$, a translate is a single point, so both assertions hold: $M \le 1 \le 2\binom{d}{d}$. Otherwise $k \ge 1$. Work in the lattice span $V = \operatorname{span}(\Lambda)$, a $k$-dimensional space with the inner product of $\R^n$, in which $\Lambda^*$ is a lattice of full rank with $(\Lambda^*)^* = \Lambda$. Coordinates in an orthonormal basis identify $V$ isometrically with $\R^k$, so results stated in $\R^k$ apply in $V$: the identification preserves duals, determinants of sublattices, and Hessians. Let $\pi_V\colon\R^n\to V$ be the orthogonal projection.

The measure comes from~\cite[\mbox{Theorem~1.1}]{LetwinReisRothvoss2026}, applied in $V$ to the full-rank lattice $\Lambda^*$, whose dual $\Lambda$ is weakly stable by hypothesis, as in the proof of~\cite[\mbox{Lemma~4.3}]{LetwinReisRothvoss2026}. It gives a symmetric random vector $Y$ in $V$ with a smooth density $f \colon V \to (0, \infty)$ such that $\nabla^2(-\nobreak\log f)(y) \succeq \alpha I_V$ for every $y \in V$, where $\alpha := 2\pi/e$, and
\[
 \sum_{z \in \Lambda^*} f(y + z) = \frac{1}{\det(\Lambda^*)} \qquad (y \in V).
\]
Let $\mu$ be the law of $Y$. By Taylor's formula and the curvature bound,
\[
 -\log f(y) \ge -\log f(0) + \nabla(-\log f)(0)\cdot y + \frac{\alpha}{2}\|y\|_2^2 \qquad (y \in V),
\]
so $f$ is bounded by a Gaussian and $Y$ has finite moments of every order. Hence every polynomial on $V$ lies in $L^2(\mu)$, and $\E Y = 0$ because $Y$ and $-Y$ have the same law. The classical subgaussian bound for a strongly log-concave density with mean zero, in the form~\cite[\mbox{Lemma~2.1(iii)}]{LetwinReisRothvoss2026}, then gives
\[
 \E\, e^{s\,u\cdot Y} \le \exp\!\left(\frac{s^2\|u\|_2^2}{2\alpha}\right) \qquad (u \in V,\ s \in \R).
\]

Now fix the translate $x + \Lambda$ and the closed ball $\mathcal{B}(c, r)$. Their intersection is finite, being a closed discrete subset of a compact ball. For each of its points $p$ put $\xi_p := \pi_V(p -\nobreak c) \in V$. Then $\|\xi_p\|_2 \le \|p - c\|_2 \le r$, and $\xi_p - \xi_{p'} = p - p'$ for any two points, because $p - p' \in \Lambda \subset V$; in particular $p \mapsto \xi_p$ is injective. The characters $\chi_p(y) := e^{2\pi i\,\xi_p\cdot y}$ are orthonormal in $L^2(\mu)$. Indeed, let $F$ be a fundamental parallelepiped of $\Lambda^*$ and let $\lambda \in \Lambda$. Since $\lambda \cdot z \in \Z$ for every $z \in \Lambda^*$, folding the integral over $V$ onto $F$ and using the sum over $\Lambda^*$ above gives
\[
 \E\, e^{2\pi i\,\lambda\cdot Y} = \int_F e^{2\pi i\,\lambda\cdot y} \sum_{z \in \Lambda^*} f(y + z)\, dy = \frac{1}{\det(\Lambda^*)} \int_F e^{2\pi i\,\lambda\cdot y}\, dy,
\]
which is $1$ for $\lambda = 0$, and $0$ for $\lambda \ne 0$ because then $y \mapsto e^{2\pi i\,\lambda\cdot y}$ is a nontrivial character of $V/\Lambda^*$. Fubini's theorem applies to the fold because the integrals over $F$ of the absolute values sum to $\int_V f = 1$. Taking $\lambda = \xi_p - \xi_{p'}$ gives $\E\,\chi_p(Y)\overline{\chi_{p'}(Y)} = 1$ if $p = p'$ and $0$ otherwise.

A ball of radius less than $1/2$, possibly $0$, holds at most one point of the translate: two points would differ by a nonzero $\lambda \in \Lambda$ with $\|\lambda\|_2 < 1$, whereas weak stability applied to the rank-one sublattice $\Z\lambda$ gives $\|\lambda\|_2 = \det(\Z\lambda) \ge 1$. Since $1 \le 2\binom{k+d}{d}$, the first assertion holds for $r < 1/2$.

Let $r \ge 1/2$, and put $v := 4\pi^2 r^2/\alpha = 2\pi e r^2$, so that $d = \lceil 2v \rceil$ and $v \ge \pi e/2 > 2$. For each point $p$, the random variable $X := 2\pi\,\xi_p\cdot Y$ satisfies $\E\, e^{sX} \le e^{vs^2/2}$ for every $s \in \R$, by the subgaussian bound with $u = 2\pi\xi_p$ and $\|\xi_p\|_2 \le r$. Lemma~\ref{lem:character-approximation} with $\ell = d + 1$ and $\rho = 2$ therefore gives the complex polynomial $Q_p(y) := P_{v,d+1}(2\pi\,\xi_p\cdot\nobreak y)$ on $V$, of degree at most $d$, with
\[
 \E\bigl|\chi_p(Y) - Q_p(Y)\bigr|^2 \le \eta_{d+1}(v, 2) = e^v 2^{-d} \le \left(\frac{e}{4}\right)^v < \left(\frac{11}{16}\right)^2 < \frac{1}{2},
\]
where the second inequality uses $d \ge 2v$, and the third uses $e < 11/4$ and $v > 2$.

Let $\mathcal P_d \subset L^2(\mu)$ be the space of complex polynomials on $V$ of degree at most $d$, of dimension at most $\binom{k+d}{d}$, and let $\Pi$ be the orthogonal projection of $L^2(\mu)$ onto $\mathcal P_d$. By the last display, each $\chi_p$ satisfies $\|\Pi\chi_p\|^2 = 1 - \operatorname{dist}(\chi_p, \mathcal P_d)^2 > 1/2$. Let $(w_i)$ be an orthonormal basis of $\mathcal P_d$. Bessel's inequality for the orthonormal family $(\chi_p)$, applied to each $w_i$, gives
\[
 \frac{1}{2}\,\#\{p\} \le \sum_p \|\Pi\chi_p\|^2 = \sum_i\sum_p \bigl|\langle w_i, \chi_p\rangle\bigr|^2 \le \sum_i \|w_i\|^2 = \dim\mathcal P_d \le \binom{k+d}{d},
\]
which yields the first assertion.

The bound~\eqref{eq:ball-log-bound} follows by scaling. Put $U := N/D^2$, $T := hD^2$, $Z := \log(3T)$ and $s_* := A_*\sqrt{N}/D$, so that $s_*^2 = A_*^2 U$ and the right side of~\eqref{eq:ball-log-bound} is $(1 +\nobreak (8\pi e +\nobreak 12)A_*^2)\,UZ$. Since $h \ge 1$ and $D \ge 1>0$, we have $T \ge 1$ and $Z \ge \log 3 > 1$, so this right side is nonnegative. By Definition~\ref{def:weak-stability}, $D^{-1}\Lambda$ is weakly stable, of the same rank $k \le hN = TU$, and $y \mapsto D^{-1}y$ maps the points of $x + \Lambda$ in a closed ball of radius $r \le A_*\sqrt{N}$ bijectively onto the points of $D^{-1}x + D^{-1}\Lambda$ in a closed ball of radius $r/D \le s_*$. If $s_* < 1/2$, then $M \le 1$, as shown above for balls of radius less than $1/2$, and $\log\max(1, M) = 0$.

Otherwise $s_* \ge 1/2$. The ball of radius $r/D$ lies in the concentric ball of radius $s_*$, so the first assertion bounds $M$ by $2\binom{k+d}{d}$ with $d = \lceil 4\pi e s_*^2 \rceil \ge 1$, and since $4s_*^2 \ge 1$,
\[
 d \le 4\pi e s_*^2 + 1 \le (4\pi e + 4) s_*^2 = (4\pi e + 4) A_*^2 U.
\]
The bound $\binom{k+d}{d} \le (e(k+\nobreak d)/d)^d$ gives $\log\binom{k+d}{d} \le d + d\log(1 +\nobreak k/d)$, where $k \le TU$. If $d \ge U$, then $k/d \le T$. If $d < U$, then $1 + k/d \le (1 +\nobreak T)U/d$, and $d\log(U/d) \le U/e$ because $y\log(1/y) \le 1/e$ for $0 < y \le 1$. In both cases $\log\binom{k+d}{d} \le d(1 +\nobreak \log(1 +\nobreak T)) + U$, and since $\log 2 < 1$,
\[
 \log\max(1, M) \le \log\Bigl(2\binom{k+d}{d}\Bigr) \le 1 + d\bigl(1 + \log(1 + T)\bigr) + U.
\]
Each of the three terms is at most a multiple of $UZ$. First, $1 \le 4s_*^2 = 4A_*^2 U \le 4A_*^2 UZ$, because $Z \ge 1$. Second, $1 + \log(1 +\nobreak T) \le 2Z$, because $1 \le Z$ and $\log(1+T)\le\log(3T)=Z$; with the bound on $d$ this gives $d(1 +\nobreak \log(1 +\nobreak T)) \le (8\pi e +\nobreak 8)A_*^2 UZ$. Third, $U \le UZ$. Adding the three bounds,
\begin{equation*}
 \log\max(1, M) \le \bigl(1 + (8\pi e + 12)A_*^2\bigr)\frac{N}{D^2}\log(3hD^2). \qedhere
\end{equation*}
\end{proof}

In fact, for $r\ge1/2$ with $v=2\pi e r^2$ and $\varepsilon=e^v2^{-d}$, Bessel's inequality gives the sharper bound $\binom{k+d}{d}/(1-\varepsilon)$. The scaled argument only uses $D>0$ and $hD^2\ge1$, while the weakening to $N/D$ in Corollary~\ref{cor:ball-rate} below uses $D\ge1$.

\begin{corollary}[The rate $N/D$]
\label{cor:ball-rate}
Let $h \ge 1$, $D \ge 1$, $N \ge 0$ and $A_* \ge 0$ be real numbers, and let $\Lambda \subset \R^n$ be a $D$-weakly stable lattice of rank at most $h N$. Then every closed ball of nonnegative radius $r \le A_*\sqrt{N}$ contains $M$ points of any translate $x + \Lambda$, where
\[
 \log\max(1, M) \le \bigl(1 + (8\pi e + 12)A_*^2\bigr)\,\frac{N}{D}\log(3h D^2).
\]
\end{corollary}

\begin{proof}
Since $D \ge 1$ and $N \ge 0$, we have $N / D^2 \le N / D$, and the other factors in~\eqref{eq:ball-log-bound} are positive since $1+(8\pi e+12)A_*^2\ge1$ and $\log(3hD^2)\ge\log 3$.
\end{proof}
The multiplier $h$ permits rank greater than $N$ at the same radius scale. The $D^{-1}$ rate suffices in the proof of Theorem~\ref{thm:hadamard-multiscale-count} because $\sum_{j\ge1}2^{-j/2}\log(3\cdot 2^j)$ converges.

\begin{remark}[Comparison with volume and spectral bounds]
\label{rem:ball-comparison}
Rank-one stability gives separation by at least one, so in the lattice span the balls of radius $1/2$ around the projected points have disjoint interiors; since they lie in a ball of radius $r+1/2$, comparing volumes gives the bound $(1+\nobreak2r)^k$. At fixed $r\ge1/2$, the ratio of $2\binom{k+d}{d}$ to $(1+\nobreak2r)^k$ changes from one rank to the next by the factor $(k+\nobreak d+\nobreak1)/((k+\nobreak1)(1+\nobreak2r))$, which decreases to $1/(1+\nobreak2r)<1$, so the binomial bound stays better after the ratio first drops below one.

The spectral argument of Letwin, Reis, and Rothvoss~\cite[\mbox{proof of Corollary~4.4}]{LetwinReisRothvoss2026} applies to translates. The orthonormal characters $\chi_p$ give an $M$-dimensional trial space. Since $\nabla\chi_p=2\pi i\xi_p\chi_p$, orthogonality makes the Dirichlet form diagonal on this space. Each diagonal entry is $4\pi^2\|\xi_p\|_2^2\le 4\pi^2 r^2$, so every Rayleigh quotient on the trial space is at most $4\pi^2r^2$. By min--max and Milman's comparison~\cite[\mbox{Theorem~1.1}]{Milman2018}, there are at least $M$ Gaussian eigenvalues $(2\pi/e)|a|$, $a\in\Z_{\ge0}^k$, at or below $4\pi^2r^2$. Thus $M\le\binom{k+m}{m}$ with $m=\lfloor2\pi e r^2\rfloor\le d$, improving the polynomial bound. At $r=1/2$, we have $d=9$ and $m=4$, and the ratio test compares $2\binom{k+9}{9}$ and $\binom{k+4}{4}$ with $2^k$. The first strict improvements occur at ranks $28$ and $10$, respectively, as the comparisons at ranks $27,28$ and $9,10$ show. At this radius two points must be opposite ends of a diameter, since their distance is at least one. For a given point there is only one opposite end, so there are at most two points. Equality is possible for every $k\ge1$: take $0$ and $e_1$ in $\Z^k$, in the ball centred at $e_1/2$.

For the scaled bound~\eqref{eq:ball-log-bound}, let $B_{\rm lat}$ denote its right-hand side and let $s := r/D$ be the radius after division by $D$. For $s<1/2$, spacing gives at most one point. For $s\ge1/2$, the scaled bound first improves on the packing formula at rank $\lfloor B_{\rm lat}/\log(1+2s)\rfloor+1$, provided that rank is at most $\min(n,hN)$.

For $s\ge0$, the spectral bound at the divided radius has degree $m=\lfloor2\pi e s^2\rfloor$. If $m=0$ it gives log bound zero. Otherwise $m\le 2\pi e A_*^2 U$, where $U=N/D^2$, $T=hD^2$ and $Z=\log(3T)$ as above. With $k\le TU$, the same binomial estimate gives
\[
 \log\binom{k+m}{m}\le m(1+\log(1+T))+U/e\le4\pi e A_*^2 UZ+U/e<B_{\rm lat},
\]
since $U>0$ and $Z>1$. The term $U/e$ in the first inequality comes from $m\log(U/m)\le U/e$ when $m<U$. For $s\ge1/2$ we have $m\ge1$, so the spectral bound is strictly stronger throughout the range of the packing comparison.

The binomial estimate in the proof of Letwin, Reis, and Rothvoss~\cite[\mbox{Lemma~4.3}]{LetwinReisRothvoss2026} also gives a bound of the form~\eqref{eq:ball-log-bound} with a constant depending only on $A_*$ for balls with radius $r\le A_*\sqrt N$. For at most one lattice point the logarithm is zero; otherwise rank-one stability gives $2r\ge D$, and subtracting a point of $(x+\nobreak\Lambda)\cap\mathcal B(c,r)$ and scaling by $D^{-1}$ injects the intersection into the origin-centred ball of radius $2r/D$ in the weakly stable lattice $D^{-1}\Lambda$. Since $2r/D\ge1$, the binomial estimate there has degree $O((r/D)^2)$, and applying $\binom{k+d}{d}\le(e(1+\nobreak k/d))^d$ with $k\le hN$ and a degree bound of order $A_*^2N/D^2$ yields the bound, with the condition $4A_*^2N/D^2\ge1$ absorbing the binomial prefactor. The paper~\cite{LetwinReisRothvoss2026} is a preprint; as noted under Formal verification, the supplement proves the existence direction of its Theorem~1.1 directly in Lean.
\end{remark}

\section{Counting realizations of a prescribed Gram}
\label{sec:gram-counts}

For fixed $n\ge t\ge1$, Felber~\cite[\mbox{\S~1 and Theorem~1.1}]{Felber2026} gives an asymptotic formula for the number of $n\times t$ integer matrices $T$ with $T^{\mathsf T}T\preceq R$ as $\lambda_{\min}(R)\to\infty$, where $\preceq$ is the positive semidefinite order, and his Proposition~3.4 bounds the count for an exact nonzero positive semidefinite integer Gram $G$ by $O_{t,n}(\operatorname{pdet}(G)^{n/2})$, where $\operatorname{pdet}$ is the product of the nonzero eigenvalues. For $G=nI_t$ this power contributes $(nt/2)\log n$ to the logarithm of the bound, whereas the capped estimates below have constants uniform in $t$ and $n$.

For any $G \in \Z^{t \times t}$, let
\[
 \mathcal A(G; t, n) := \{A \in \Z^{t\times n} : A A^{\mathsf T} = G\}
\]
denote the set of realizations of $G$, the $t \times n$ integer matrices with Gram matrix $G$. A nonempty set of realizations requires $G$ to be symmetric positive semidefinite. For a rational subspace $V \subseteq \R^n$ write $\Lambda(V) := \Z^n \cap V$ for its saturated integer lattice. Covolumes $\det \Lambda$ and duals $\Lambda^*$ of lattices $\Lambda$ are as in Section~\ref{sec:lattice-points}, with $\det(\{0\}) = 1$. Every nonzero saturated sublattice $\Lambda(V) = V \cap \Z^n$ of a rational subspace $V \subset \R^n$ has integral basis vectors and therefore satisfies $\det \Lambda(V) \ge 1$. For $s > 0$ and a discrete set $X \subset \R^n$ write $\rho_s(X) := \sum_{x \in X} e^{-\pi\|x\|_2^2/s^2}$ for its Gaussian mass. Weakly stable and $D$-weakly stable lattices are as in Definition~\ref{def:weak-stability}. The reverse Minkowski theorem~\cite[\mbox{Theorem~1.2}]{RegevStephensDavidowitz2024} states that $\rho_{1/\sigma}(\Lambda) \le 3/2$ for every weakly stable lattice $\Lambda$ of rank at most $n$, where $\sigma = 10(\log n +\nobreak 2)$; by Poisson summation also $\rho_{1/\sigma}(x +\nobreak \Lambda) \le \rho_{1/\sigma}(\Lambda)$ for $x \in \operatorname{span}(\Lambda)$. For a lattice $\Lambda$ and a subspace $Y \subseteq \operatorname{span}(\Lambda)$ spanned by $\Lambda \cap Y$ (complements taken inside $\operatorname{span}(\Lambda)$) we use the quotient coarea identity $\det \Lambda = \det(\Lambda \cap\nobreak Y)\det(\pi_{Y^\perp}\Lambda)$ and the dual coarea identity $\det(\Lambda^* \cap\nobreak Y^\perp) = \det(\Lambda \cap\nobreak Y)/\det \Lambda$. Extend a basis of $\Lambda\cap Y$ to a basis of $\Lambda$. Its determinant factors into the volumes in $Y$ and in the projected complement, and the dual of that projection is $\Lambda^*\cap Y^\perp$.

The proofs of Theorems~\ref{thm:hadamard-multiscale-count} and~\ref{thm:integer-gram-subquadratic} both encode realizations of $G$ by recording a small set of \emph{anchors} and indexing the remaining rows in \emph{catalogues} whose log sizes give their \emph{cost} in nats. In the orthogonal complement $W$ of the anchors, the largest minimizer $U$ of the determinant potential below splits each remaining row into its Gram-fixed projection on $W^\perp$, an $R$-weakly stable quotient translate in $W\cap U^\perp$, and a vector in the scaled dual $R\Lambda(U)^*\subset U$. This is the subspace at slope $\log R$ in the lattice Harder--Narasimhan filtration~\cite{HarderNarasimhan1975,RegevStephensDavidowitz2024,Stuhler1976}.

\subsection*{The determinant potential and the two lattices}
Fix rows $a_1,\dots,a_t\in\Z^n$. For $S\subseteq[t]$, write $W_S$ for the orthogonal complement of the span of the rows with indices in $S$.
For any rational subspace $V \subset \R^n$ and scale $R \ge 1$, define
\[
 P_R(V) := \log \det \Lambda(V) - \dim(V)\log R \ge -\dim(V)\log R \ge -n\log R.
\]
For rational subspaces $V_1,V_2\subseteq\R^n$, Stuhler's determinant inequality~\cite[\mbox{Lemma~2.4}]{RegevStephensDavidowitz2024} applied to the saturated sublattices $\Lambda(V_1),\Lambda(V_2)\subseteq\Z^n$ gives $\det(\Lambda(V_1)+\Lambda(V_2))\det\Lambda(V_1\cap V_2)\le\det\Lambda(V_1)\det\Lambda(V_2)$. Since saturating the sum can only decrease its covolume and the dimension terms cancel, we obtain
\begin{equation}
\label{eq:potential-submodularity}
 P_R(V_1 \cap V_2) + P_R(V_1 + V_2) \le P_R(V_1) + P_R(V_2).
\end{equation}
Minimize over rational subspaces $V\subseteq W_S$ and denote the minimum by $\Phi_R(S)$. A candidate with $P_R(V)\le P_R(\{0\})=0$ satisfies $\det\Lambda(V)\le R^n$. In positive dimension the exterior product of an integral basis of $\Lambda(V)$ has integer coordinates, has norm $\det\Lambda(V)$, and determines $V$. There are only finitely many such products of bounded norm in each degree. Including the zero subspace, the minimum is therefore attained and belongs to $[-n\log R,0]$. By submodularity~\eqref{eq:potential-submodularity}, minimizers of $P_R$ inside $W_S$ are closed under sums, so there is a unique largest minimizer $U = U(W_S) \subseteq W_S$. Moreover, $U$ satisfies the nesting property: whenever $W_{S'} \subseteq W_S$, taking $V_1 = U(W_{S'}) \subseteq W_S$ and $V_2 = U(W_S) \subseteq W_S$ puts $V_1 \cap V_2 \subseteq W_{S'}$ and $V_1 + V_2 \subseteq W_S$, so~\eqref{eq:potential-submodularity} together with minimality of $U(W_{S'})$ on $W_{S'}$ gives $P_R(V_1 +\nobreak V_2) \le P_R(V_2) = \Phi_R(S)$, whence $V_1 + V_2 = U(W_S)$ and $U(W_{S'}) \subseteq U(W_S)$.

Write $\Lambda(U)^* \subset U$ for the dual of $\Lambda(U)$ inside $U$, and define
\[
 \Lambda_{\mathrm{dual}} := R \Lambda(U)^* \subset U, \qquad Q := \pi_{W_S \cap U^\perp}(\Lambda(W_S)) \subset W_S \cap U^\perp.
\]
Both $\Lambda_{\mathrm{dual}}$ and $R^{-1}Q$ are weakly stable. The spans tested below are rational because the unscaled dual and the quotient projection have rational bases. Scaling the dual by $R$ does not change the spans of its sublattices.
\begin{itemize}
\item For any nonzero sublattice $Y' \subseteq \Lambda_{\mathrm{dual}}$ with rational span $Y := \operatorname{span}_{\R}(Y') \subseteq U$, saturation gives $\det(Y') \ge \det(\Lambda_{\mathrm{dual}} \cap\nobreak Y)$ and dual coarea gives $\det(\Lambda(U)^* \cap\nobreak Y) = \det(\Lambda(U \cap\nobreak Y^\perp))/\det(\Lambda(U))$, whence
\[
\begin{gathered}
 \log\det(Y') \ge \log\det(\Lambda_{\mathrm{dual}} \cap Y) = \log\det\Lambda(U \cap Y^\perp) - \log\det\Lambda(U) + \dim(Y)\log R \\
 = P_R(U \cap Y^\perp) - P_R(U) \ge 0
\end{gathered}
\]
by minimality of $U$.
\item For any nonzero sublattice $Z' \subseteq Q$ with rational span $Z := \operatorname{span}_{\R}(Z') \subseteq W_S \cap U^\perp$, saturation gives $\det(Z') \ge \det(Q \cap\nobreak Z)$ and the preimage of $Z$ in $W_S$ is $U+Z$. Quotient coarea on $\Lambda(U+Z)$ gives $\det(Q \cap\nobreak Z) = \det(\Lambda(U +\nobreak Z))/\det(\Lambda(U))$, whence
\[
\begin{gathered}
 \log\!\left(\frac{\det(Z')}{R^{\rank Z'}}\right) \ge \log\!\left(\frac{\det(Q \cap Z)}{R^{\dim Z}}\right) = \log\det\Lambda(U + Z) - \log\det\Lambda(U) - \dim(Z)\log R \\
 = P_R(U + Z) - P_R(U) > 0.
\end{gathered}
\]
\end{itemize}
The last inequality is strict because $U+Z$ strictly contains the largest minimizer $U$. Thus $\Lambda_{\mathrm{dual}}$ is weakly stable and every nonzero rank-$r$ sublattice of $Q$ has covolume strictly greater than $R^r$.

\subsection{The per-row cap at doubling scales}
\label{subsec:multiscale}

\begin{theorem}[The multiscale bound]
\label{thm:hadamard-multiscale-count}
There exists an absolute constant $C > 0$ such that for all $n \ge 2$,
\[
 \log \max(1, H(n)) \le \frac{C n^2}{\log(3n)}.
\]
More generally, for every $K \ge 1$ there is a constant $C_2(K) > 0$ such that for every $n \ge 1$, every $1 \le t \le n$ and every symmetric $G \in \Z^{t\times t}$ with $\max_i G_{ii} \le K^2 n$,
\[
 \log \max\bigl(1, |\{A \in \Z^{t\times n} : A A^{\mathsf T} = G\}|\bigr) \le C_2(K) \frac{n^2}{\log(3n)}.
\]
\end{theorem}

\begin{proof}
We encode the integer realizations, using catalogues from the preceding scale for later determinant jumps. The empty realization set requires no code. Fix $K\ge1$, $n$, $t$ and $G$ as in the statement. The decoder knows these inputs and the scales, thresholds and radii they determine. Each entry of a realization has absolute value at most $K\sqrt n$, so $|\mathcal A(G;t,n)|\le(2K\sqrt n+\nobreak1)^{n^2}$ since $t\le n$. Increasing $C_2(K)$ covers the widths below any fixed threshold $n_0(K)$. For $n\ge n_0(K)$, let $a_1,\dots,a_t$ be the rows of $A\in\mathcal A(G;t,n)$, so $\|a_i\|_2^2=G_{ii}\le K^2n$.

\proofstep{Step 1 (Anchor sets have submodular minimum potential)}
Use the minimum potential $\Phi_R(S)$ defined above and denote its largest minimizing subspace by $U_R(S)$. Fix any upper scale $R_{\max}\ge1$. For $1\le R\le R_{\max}$, the exterior product argument bounds the candidates for all these minima by the same finite set, using $\det\Lambda(V)\le R_{\max}^n$. Similarly, by~\eqref{eq:potential-submodularity}, for any $S, S' \subseteq [t]$, $V_1 = U_R(S) \subseteq W_S$ and $V_2 = U_R(S') \subseteq W_{S'}$ satisfy $V_1 \cap V_2 \subseteq W_S \cap W_{S'} = W_{S \cup S'}$ and $V_1 + V_2 \subseteq W_S + W_{S'} \subseteq W_{S \cap S'}$ (even when $W_{S \cap S'} \supsetneq W_S + W_{S'}$), yielding the submodularity of the minimum potential:
\begin{equation}
\label{eq:minimum-potential-submodularity}
 \Phi_R(S \cup S') + \Phi_R(S \cap S') \le \Phi_R(S) + \Phi_R(S').
\end{equation}
Define the potential rise and the rank drop of $i \notin S$ by
\[
 d_R(i \mid S) := \Phi_R(S \cup \{i\}) - \Phi_R(S) \ge 0, \qquad k_R(i \mid S) := \dim U_R(S) - \dim U_R(S \cup \{i\}) \ge 0.
\]

\proofstep{Step 2 (Rises increase with scale and telescope)}
Two monotonicities govern $d_R(i \mid\nobreak S)$:
\begin{enumerate}
\item[(i)] If $S \subseteq S'$ and $i \notin S'$, then $d_R(i \mid\nobreak S') \le d_R(i \mid\nobreak S)$, by~\eqref{eq:minimum-potential-submodularity} applied to $S'$ and $S \cup \{i\}$.
\item[(ii)] As a function of $\log R$ on any compact interval $[0, \log R_{\max}]$, $\Phi_R(S)$ is the continuous pointwise minimum of the finitely many affine functions $\log R \mapsto \log\det\Lambda(V) - (\dim V)\log R$, hence concave and piecewise affine with derivative $-\dim U_R(S)$ almost everywhere. Thus $d_R(i \mid\nobreak S)$ has derivative $\dim U_R(S) - \dim U_R(S \cup\nobreak \{i\}) = k_R(i \mid\nobreak S) \ge 0$ almost everywhere and is nondecreasing in $R$.
\end{enumerate}
For consecutive scales $R$ and $2R$, every $V$ obeys $P_{2R}(V) - P_R(V) = -(\dim V)\log 2 \in [-\nobreak n\log 2, 0]$, so $\Phi_{2R}(S) - \Phi_R(S) \in [-\nobreak n\log 2, 0]$. Along any chain $\varnothing = S_0 \subset S_1 \subset \dots \subset S_m$ with $S_u = S_{u-1} \cup \{i_u\}$, every summand below is nonnegative by~(ii), and telescoping gives
\begin{equation}
\label{eq:telescope-bound}
\begin{aligned}
 &\sum_{u=1}^m \bigl(d_{2R}(i_u \mid S_{u-1}) - d_R(i_u \mid S_{u-1})\bigr) \\
 &\qquad = \bigl(\Phi_{2R}(S_m) - \Phi_R(S_m)\bigr) - \bigl(\Phi_{2R}(\varnothing) - \Phi_R(\varnothing)\bigr) \le n\log 2.
\end{aligned}
\end{equation}

\proofstep{Step 3 (Terminal pairs give short row catalogues)}
Call a pair $(R, S_*)$ with $2 \le R \le 2(\log(3n))^2$ and $S_* \subseteq [t]$ a \emph{terminal pair} if
\[
 d_R(i \mid S_*) < \frac{\log n}{10} \qquad\text{and}\qquad k_R(i \mid S_*) < k_0 := \lfloor n^{1/10}\rfloor \qquad \forall i \notin S_*.
\]
Fix a terminal pair $(R, S_*)$. Define the catalogue radius in advance as
\[
 L_\star := 60\,n^{3/20}(\log n + 2),
\]
which depends only on $n$. Put $W = W_{S_*}$, $U = U_R(S_*)$, $Q = \pi_{W \cap U^\perp}(\Lambda(W))$, and $\Lambda_{\mathrm{dual}} = R \Lambda(U)^* \subset U$. The determinant-potential setup above shows that $Q$ is $R$-weakly stable and $\Lambda_{\mathrm{dual}}$ is weakly stable. Write $A_{S_*}$ for the matrix of anchor rows in their recorded order,
$G_{S_*,i}$ for the corresponding column of inner products, and $X^+$
for the Moore--Penrose pseudoinverse. For each remaining row $a_i$
($i\notin S_*$), the three orthogonal components contribute as follows.
\begin{itemize}
\item Its $W^\perp$-component $\pi_{W^\perp}(a_i) = (A_{S_*})^+ G_{S_*, i}$ is uniquely determined by $G_{S_*, i}$ and the anchor rows $(a_j)_{j \in S_*}$.
\item Choosing any fixed deterministic representative $z_0(A_{S_*}, G_{S_*, i}) \in \Z^n$ with $A_{S_*} z_0 = G_{S_*, i}$ (which exists since $a_i \in \Z^n$) places $\pi_{W \cap U^\perp}(a_i)$ in the intersection of a fixed translate of $Q$ with $\mathcal{B}(0,K\sqrt n)$. If $W \cap U^\perp = \{0\}$, there is $1$ choice ($\pi_{W \cap U^\perp}(a_i) =\nobreak 0$). Otherwise Corollary~\ref{cor:ball-rate} applies with $N = n$, $h = 1$, $D = R$ and $A_* = K$: the lattice $Q$ is $R$-weakly stable of rank at most $n$, $R \ge 2$, and the ball has radius $K\sqrt{n}$. It bounds the natural logarithm of the number of candidate $(W \cap\nobreak U^\perp)$-components by $(1 +\nobreak (8\pi e +\nobreak 12)K^2)\,n\log(3R^2)/R$, and since $\log(3R^2) \le 2\log(3R)$, by $C_{\mathrm{quot}}(K) n \log(3R)/R$ with $C_{\mathrm{quot}}(K) := 2(1 +\nobreak (8\pi e +\nobreak 12)K^2)$.
\item On $U$, $z := R\pi_U(a_i)$ belongs to the sublattice $\Gamma := \Lambda_{\mathrm{dual}} \cap U_R(S_* \cup\nobreak \{i\})^\perp$ of rank $k:=k_R(i\mid\nobreak S_*)<k_0$. Indeed, integrality of $a_i\cdot v$ for $v\in\Lambda(U)$ gives membership in the scaled dual. Also $a_i\perp W_{S_*\cup\{i\}}$, so its projection into $U$ is orthogonal to the smaller minimizing subspace. Here $U'=U_R(S_*\cup\nobreak\{i\})\subseteq U$ and $\Lambda(U')$ is saturated in $\Lambda(U)$, so extending a basis of $\Lambda(U')$ to a basis of $\Lambda(U)$ yields complementary dual vectors that form a basis of $\Lambda(U)^*\cap(U')^\perp$; by dual coarea, $\Gamma$ has covolume $\Delta=R^k\det\Lambda(U')/\det\Lambda(U)=\exp(d_R(i\mid\nobreak S_*))\in[1,n^{1/10})$. If $k=0$, then $z = 0$ gives $1$ choice. For $k \ge 1$, let $Y \subseteq \Gamma^*$ be any nonzero sublattice and put $V_Y := \operatorname{span}_{\R}(Y) \subseteq \operatorname{span}(\Gamma)$. Saturation gives $\det(Y) \ge \det(\Gamma^* \cap\nobreak V_Y)$, and dual coarea inside $\operatorname{span}(\Gamma)$ gives $\det(\Gamma^* \cap\nobreak V_Y) = \det(\Gamma \cap\nobreak V_Y^\perp)/\Delta \ge \Delta^{-1}$ (since $\Gamma \cap V_Y^\perp \subseteq \Lambda_{\mathrm{dual}}$ is either $\{0\}$ or a nonzero sublattice of the weakly stable lattice $\Lambda_{\mathrm{dual}}$, giving $\det(\Gamma \cap\nobreak V_Y^\perp) \ge 1$). Since $\Delta \ge 1$ and $\rank(Y) \ge 1$, $\det(\Delta Y) = \Delta^{\rank(Y)}\det(Y) \ge \Delta^{\rank(Y)-1} \ge 1$, so $\Delta \Gamma^*$ is weakly stable (Definition~\ref{def:weak-stability}). Reverse Minkowski~\cite[\mbox{Theorem~1.2}]{RegevStephensDavidowitz2024}, applied to the rank-$k$ lattice $\Delta \Gamma^*$, gives $\rho_{1/\sigma_\Gamma}(\Gamma^*) \le 3/2$ at $\sigma_\Gamma := 10\Delta(\log k +\nobreak 2)$. For $x\in\operatorname{span}(\Gamma)$, Poisson summation gives
\[
 \frac{\rho_{\sigma_\Gamma}(\Gamma+x)}{\rho_{\sigma_\Gamma}(\Gamma)} \ge \frac{2 - \rho_{1/\sigma_\Gamma}(\Gamma^*)}{\rho_{1/\sigma_\Gamma}(\Gamma^*)} \ge \frac{1}{3}.
\]
For the shifted tail bound of Banaszczyk~\cite[\mbox{Lemma~1.5(ii), p.~630}]{Banaszczyk1993},
we use the stronger form in~\cite[\mbox{Lemma~2.1}]{RegevStephensDavidowitz2024}.
With $a=2\sigma_\Gamma\sqrt{k}$, it gives
\[
 \rho_{\sigma_\Gamma}((\Gamma+x)\setminus\mathcal B(0,a))
 < 2(8\pi e)^{k/2}e^{-4\pi k}\rho_{\sigma_\Gamma}(\Gamma)
 < \tfrac13\rho_{\sigma_\Gamma}(\Gamma).
\]
The translate therefore meets the ball of radius $a$, so
the covering radius $\mu_{\mathrm{cov}}(\Gamma)$, the supremum of distances from points of its span to $\Gamma$, is at most $2\sigma_\Gamma\sqrt{k}$.
Greedily choosing a closest point of $\Gamma$ at distance at most $\mu_{\mathrm{cov}}(\Gamma)$ from a vector of norm $2\mu_{\mathrm{cov}}(\Gamma)$ in $\operatorname{span}(\Gamma)$ orthogonal to the previously chosen vectors ($1 \le u \le k$) produces $k$ linearly independent vectors of $\Gamma \subseteq \Lambda_{\mathrm{dual}}$ spanning $\operatorname{span}(\Gamma)$ over $\R$, each of norm at most
\[
 3\mu_{\mathrm{cov}}(\Gamma) \le 6\sigma_\Gamma\sqrt{k} = 60\,\Delta\sqrt{k}(\log k + 2) < 60\,n^{3/20}(\log n + 2) = L_\star,
\]
since $1 \le k < k_0 \le n^{1/10}$ and $\Delta < n^{1/10}$ give $\Delta\sqrt{k} < n^{3/20}$ and $\log k + 2 < \log n + 2$. Hence every such spanning vector lies in the set $\Lambda_{\mathrm{dual}} \cap \mathcal{B}(0, L_\star)$, which $(R, S_*)$ and $(a_j)_{j \in S_*}$ determine. The first assertion of Proposition~\ref{prop:ball-binomial-count}, applied to the weakly stable lattice $\Lambda_{\mathrm{dual}}$, of rank at most $n$, and the ball of radius $L_\star$ about the origin, with degree $g := \lceil 4\pi e L_\star^2 \rceil$, bounds
\[
\begin{gathered}
 |\Lambda_{\mathrm{dual}} \cap \mathcal{B}(0, L_\star)| \le 2\binom{\rank(\Lambda_{\mathrm{dual}}) + g}{g} \le 2\binom{n + g}{g} \\
 \le \exp\!\left(O\bigl(L_\star^2 \log(3n)\bigr)\right) = \exp\!\left(O\bigl(n^{3/10}\log^3(3n)\bigr)\right),
\end{gathered}
\]
giving a finite subspace catalogue (including $\{0\}$ for $k = 0$) of at most $1+\sum_{d=1}^{k_0-1} M_\star^d$ subspaces $V\subseteq U$, where $M_\star$ is the short-vector count just bounded, and within each $V$ at most $(1 +\nobreak 2R K \sqrt{n})^{k_0}$ lattice points of $\Lambda_{\mathrm{dual}} \cap V \cap \mathcal{B}(0, R K \sqrt{n})$ (since the shortest nonzero vector length satisfies $\lambda_1(\Lambda_{\mathrm{dual}}) \ge 1$). Ordering both the subspaces and their lattice points by a fixed deterministic rule gives a combined log catalogue size of at most $\nu_n := C_{\mathrm{sp}}(K)n^{2/5}\log^4(3n)$ for a constant depending only on $K$ (absorbing $(1 +\nobreak 2 R K \sqrt{n})^{k_0} = \exp(O_K(n^{1/10}\log(3n)))$, which uses $R \le 2(\log(3n))^2$ and $n \ge n_0(K)$).
\end{itemize}
Hence, with $n$, $t$, $K$ and $G$ fixed, the terminal pair $(R, S_*)$, its anchor rows $(a_j)_{j \in S_*}$ and an index $i \notin S_*$ determine a catalogue $\mathcal C_i(R, S_*)$ that contains $a_i$ and has log size at most $\nu_n + C_{\mathrm{quot}}(K) n\log(3R)/R$. The index enters only through $G_{S_*, i}$, which fixes the $W^\perp$-component and the translate of $Q$; the part in $U$ is the same for every index.

\proofstep{Step 4 (The dyadic costs sum geometrically)}
The code records anchors at the dyadic scales, one stage per scale. A rank jump costs $O_K(n)$ nats but is rare at every stage; a determinant jump of a later stage is charged to the telescope~\eqref{eq:telescope-bound} between its scale and the previous one, and costs only a position in the catalogue of the previous scale.

Set $R_j := 2^{j+1}$ for $0 \le j \le T$, where $T$ is the least index with $R_T \ge (\log(3n))^2$, keep $k_0 = \lfloor n^{1/10} \rfloor$, and put
\[
 w_0 := \frac{\log n}{20}, \qquad w_j := w_0 + \frac{\log n}{100}\sum_{u=1}^j 2^{-u/2} \quad (1 \le j \le T).
\]
Every scale lies in the range that a terminal pair allows: $R_0 = 2$, $R_j = 2R_{j-1}$, and $R_T < 2(\log(3n))^2$ by the minimality of $T$. The thresholds increase by $w_j - w_{j-1} = 2^{-j/2}(\log n)/100$. Since $\sum_{u \ge 1} 2^{-u/2} = 1 + \sqrt{2}$, each threshold satisfies $w_j < (1/20+\nobreak (1+\nobreak\sqrt{2})/100)\log n < (\log n)/10$. There are $O(\log\log n)$ stages.

Stage $j$, for $j = 0, 1, \dots, T$ in turn, starts from $S := S_*^{(j-1)}$, with $S_*^{(-1)} := \varnothing$. While some $i \notin S$ has $k_{R_j}(i \mid\nobreak S) \ge k_0$ or $d_{R_j}(i \mid\nobreak S) \ge w_j$, it appends the least such $i$ to $S$; when no such $i$ is left, it stops with $S_*^{(j)} := S$. The rows appended at any stage are the anchors. Each anchor is recorded with a type, read from its rank drop and potential rise when it is appended, with $S$ the set just before it. An anchor with $k_{R_j}(i \mid\nobreak S) \ge k_0$ is recorded as a \emph{rank jump}, whatever its potential rise; every other anchor, which has $k_{R_j}(i \mid\nobreak S) < k_0$ and $d_{R_j}(i \mid\nobreak S) \ge w_j$, is recorded as a \emph{determinant jump}. When stage $j$ stops, every $i \notin S_*^{(j)}$ has $k_{R_j}(i \mid\nobreak S_*^{(j)}) < k_0$ and $d_{R_j}(i \mid\nobreak S_*^{(j)}) < w_j < (\log n)/10$, so $(R_j, S_*^{(j)})$ is a terminal pair.

Three counts bound the anchors. First, each stage has at most $\lfloor n/k_0 \rfloor$ rank jumps: a rank jump lowers $\dim U_{R_j}(S)$ by at least $k_0$, no append raises it (Step~1), and it lies in $\{0, \dots, n\}$. Second, stage $0$ has at most $\lfloor n\log 2/w_0 \rfloor = O(n/\log n)$ anchors whose potential rise when appended is at least $w_0$, and so at most that many determinant jumps: each such append raises $\Phi_2(S)$ by at least $w_0$, no append lowers it, and it lies in $[-\nobreak n\log 2, 0]$. Third, let $j \ge 1$, and let $i$ be an anchor of stage $j$, appended to the set $S \supseteq S_*^{(j-1)}$, whose potential rise $d_{R_j}(i \mid\nobreak S)$ is at least $w_j$. Since $i \notin S_*^{(j-1)}$, the stopping rule of stage $j-1$ gives $d_{R_{j-1}}(i \mid\nobreak S_*^{(j-1)}) < w_{j-1}$, and monotonicity~(i) of Step~2 carries this bound to the larger set: $d_{R_{j-1}}(i \mid\nobreak S) < w_{j-1}$. As $d_{R_j}(i \mid\nobreak S) \ge w_j$, the term $d_{R_j}(i \mid\nobreak S) - d_{R_{j-1}}(i \mid\nobreak S)$ exceeds $w_j - w_{j-1} = ((\log n)/100)2^{-j/2}$. Apply~\eqref{eq:telescope-bound} with $R = R_{j-1}$ and $2R = R_j$ to the chain of all anchors in the order of their appends, from $\varnothing$ through $S_*^{(j)}$. The set before $i$ in this chain is the set $S$ to which $i$ was appended, so the term of $i$ is the one just bounded, and the other terms are nonnegative by~(ii). Hence stage $j$ has fewer than
\[
 C_{\mathrm{jump}}\,\frac{n\,2^{j/2}}{\log n}, \qquad C_{\mathrm{jump}} := 100\log 2,
\]
such anchors, and fewer than that many determinant jumps.

The code of $A$ has four parts. (a) The number $s_j$ of anchors added at each stage, their ordered indices and their types. (b) All stage-zero anchors and rank jumps, recorded as rows. By Cauchy--Schwarz each has $\ell_1$-norm at most $Kn$, so counting signed compositions (a sign pattern and an $\ell_1$-bounded vector of nonnegative integers) places it in a catalogue of at most $2^n\binom{n+\lfloor Kn\rfloor}{n}$ rows. (c) Each determinant jump $i$ of stage $j\ge1$, recorded by its position in $\mathcal C_i(R_{j-1},S_*^{(j-1)})$. (d) Each $i\notin S_*^{(T)}$, recorded by its position in $\mathcal C_i(R_T,S_*^{(T)})$. The stopping rule gives the terminal pairs needed in (c) and (d), and each row occurs in exactly one of (b), (c) and (d).

Part (a) has at most $(t+1)^{T+1}n^n2^n$ possibilities, thus $O(n\log(3n))$ nats. Part (b) uses $O_K(n)$ nats per full row and has at most $(T+1)\lfloor n/k_0\rfloor+\lfloor n\log2/w_0\rfloor$ rows. In (c) and (d) the part in $U$ costs at most $n\nu_n$ in all. For the rest, charge each of the determinant jumps at stage $j$ the quotient estimate at $R_{j-1}=2^j$, and the remaining rows the estimate at $R_T$. Summing gives
\begin{multline*}
 O_K\!\left(n\log(3n) + n^{19/10}\log\log(9n) + \frac{n^2}{\log(3n)}\right) + n\nu_n \\*
 + \sum_{j=1}^T C_{\mathrm{jump}}\frac{n\,2^{j/2}}{\log n}\cdot\frac{C_{\mathrm{quot}}(K)\,n\log(3 \cdot 2^j)}{2^j} + n \cdot \frac{C_{\mathrm{quot}}(K)\,n\log(3R_T)}{R_T}.
\end{multline*}
The first term pays for (a) and (b); $n\nu_n$ pays for the part in $U$ of every catalogue position; the sum pays for the rest of the positions of the determinant jumps of stages $1$ to $T$; and the last term pays for the rest of the positions of the rows outside $S_*^{(T)}$. The sum is at most $C_{\mathrm{jump}}C_{\mathrm{quot}}(K)\,(n^2/\log n)\sum_{j \ge 1} 2^{-j/2}\log(3 \cdot\nobreak 2^j)$, and the series converges because its terms are $O((1+\nobreak j)2^{-j/2})$. Since $x \mapsto \log(3x)/x$ decreases for $x \ge 1$ and $R_T \ge (\log(3n))^2$, the last term is $O_K(n^2\log\log(9n)/(\log(3n))^2)$. With $n\nu_n = O_K(n^{7/5}\log^4(3n))$, the number of codes has natural logarithm $O_K(n^2/\log(3n))$.

\proofstep{Step 5 (The code determines $A$)}
The decoder knows $n$, $t$, $K$ and $G$, and so the scales $R_j$, the thresholds $w_j$ and the radius $L_\star$. It first reads the stage lengths, the anchor indices and their types, and decodes the anchors of stage $0$ from their entries, which part~(b) records in full. Suppose that for some $j \ge 1$ it has the rows of all anchors in $S_*^{(j-1)}$. From $G$ and these rows it computes $W := W_{S_*^{(j-1)}}$, $U := U_{R_{j-1}}(S_*^{(j-1)})$, $Q$ and $\Lambda_{\mathrm{dual}}$ as in Step~3 at the scale $R_{j-1}$, and from them the catalogue $\mathcal C_i(R_{j-1}, S_*^{(j-1)})$ for each index $i$ of stage $j$. It decodes a rank jump of stage $j$ from its entries in part~(b). For a determinant jump $i$ it computes $p_{W^\perp} := \pi_{W^\perp}(a_i) = (A_{S_*^{(j-1)}})^+ G_{S_*^{(j-1)}, i}$. It reads the position of $p_{W\cap U^\perp} := \pi_{W\cap U^\perp}(a_i)$ among the points of the translate of $Q$ in $\mathcal{B}(0, K\sqrt{n})$, in a fixed order (with $p_{W\cap U^\perp} = 0$ if $W \cap U^\perp = \{0\}$). It then reads the position of a subspace $V$ in the subspace catalogue, which contains $V = \{0\}$, and the position of $z := R_{j-1}\pi_U(a_i)$ among the points of $\Lambda_{\mathrm{dual}} \cap V \cap \mathcal{B}(0, R_{j-1}K\sqrt{n})$, in a fixed order. Finally it sets $a_i = p_{W^\perp} + p_{W\cap U^\perp} + z/R_{j-1}$. This gives the rows of $S_*^{(j)}$. After stage $T$ the decoder recovers each row $i \notin S_*^{(T)}$ in the same way from $\mathcal C_i(R_T, S_*^{(T)})$.

Hence $|\mathcal A(G; t, n)|$ is at most the number of codes, and Step~4 gives, for $n \ge n_0(K)$,
\[
 \log\max\bigl(1, |\mathcal A(G; t, n)|\bigr) \le C_2(K)\, \frac{n^2}{\log(3n)};
\]
if $\mathcal A(G; t, n)$ is empty, the left side is $0$. The first bound follows at $K=1$, $t=n$ and $G=nI_n$, since $\mathcal A(nI_n;n,n)$ contains the Hadamard matrices.
\end{proof}

\begin{remark}[The explicit constant and crossover for Theorem~\ref{thm:hadamard-multiscale-count}]
\label{rem:multiscale-constant}
The proof of Theorem~\ref{thm:hadamard-multiscale-count} gives
$C_2(1)=79\,386$ for the integer count at every $n\ge1$ and hence
$C=79\,386$ for $H(n)$. Keep $\log(3R^2)$ in the quotient estimate of
its Step~3 and write $b=\log2$. For $K=1$ and $n>1$, a row recorded in
full costs at most $\log(2^n\binom{2n}{n})\le3bn$. The stage-zero determinant jumps number at most $20bn/\log n$ and give the coefficient $60b^2$. Set $a=\log 3$, $q=2^{-1/2}$, $M_0=13+8\pi e$, $J=100b$, and $h_j=M_0(a+\nobreak2jb)$; the sum over all stages of the costs of the determinant jumps then gives the coefficient
\[
 M_1=60b^2+J\sum_{j\ge 1}q^j h_j
  =60b^2+JM_0\bigl((1+\sqrt2)a+2(4+3\sqrt2)b\bigr)
  =79\,385.53157\ldots .
\]
At order one, $H(1)=2$ and the integer bound follows from the full row catalogue. For the remaining costs at $n>1$, write $x=\log n$ and $\widetilde L=x+a$. For $x\le 432$, recording every row in full, with the catalogue of part~(b) in Step~4, gives $\log\max\{1,|\mathcal A(G;t,n)|\}\le 3bn^2$, and $3b\widetilde L<1000<M_1$.

For $x\ge 432$, set $m=T+1$, so $2^{m-1}<\widetilde L^2\le 2^m$. In Step~3 the degree $g$ satisfies $g\le124000n^{3/10}(x+\nobreak2)^2$. The short-vector set \mbox{$\Lambda_{\mathrm{dual}}\cap\mathcal B(0,L_\star)$} has size at most $2\binom{n+g}{g}\le2(n+\nobreak1)^g$, by encoding a multiset as a sorted sequence. This upper bound is at least $2$, so the number of candidate subspaces of all dimensions below $k_0$ is at most its $k_0$-th power. The log cost of choosing a subspace and then a point in it is at most
\[
 u=k_0\bigl[b+g\log(n+1)+\log(1+2R\sqrt n)\bigr]\le125000n^{2/5}(x+2)^3,
\]
using $k_0\le n^{1/10}$, $R\le2\widetilde L^2$, and $\log(1+\nobreak4\widetilde L^2\sqrt n)\le3(x+\nobreak2)$. There are at most $n$ such entries, while the stage lengths, ordered indices and types cost at most $m\log(n+\nobreak1)+n\log(2n)$ and the rank jumps cost at most $3bnm\lfloor n/k_0\rfloor$. With $k_0\ge n^{1/10}/2$ and $m\le x+2$, these three costs, multiplied by $\widetilde L/n^2$, sum to at most
\[
 2(x+2)^2e^{-x}+6(x+2)^2e^{-x/10}+125000(x+2)^4e^{-3x/5}
 \le126000(x+2)^4e^{-x/10}<1/x.
\]
The function $x(x+\nobreak2)^4e^{-x/10}$ decreases for $x\ge432$. At $x=432$, use $126000\cdot432\cdot434^4<\nobreak(27/10)^{43}<\nobreak e^{43.2}$.

Step~4 now bounds the normalized log count by
\[
 \frac{\widetilde L}{x}\left(60b^2+J\sum_{j=1}^{m-1}q^jh_j\right)+\frac{\widetilde Lh_m}{2^m}+\frac1x
 \le M_1+\frac{aM_1+1}{x}-(2J-1)q^mh_m .
\]
Here the omitted series tail is at least $2Jq^mh_m$ because $h_j$ increases and $q>1/2$, and $\widetilde L/2^m\le q^m$. The right-hand side is below $M_1$: the inequalities $2^{m-1}< (x+a)^2$ and $x+a<\sqrt2 x$ give $1/x<2q^m$, and $2^m\ge432^2>e^{10}$ gives $h_m>1620$ and $(2J-\nobreak1)h_m>2(aM_1+\nobreak1)$. The arithmetic record in the supplement verifies the numerical inequalities used in this remark.

For the rounded constant $C=79\,386$, the estimate beats the trivial logarithmic bound $n(n+\nobreak1)(\log 2)/2$ exactly when $(1+\nobreak1/n)\log(3n)>2C/\log 2$; the left side increases for $n\ge1$, and at equality $\log n$ lies between $229058.478419733$ and $229058.478419734$. Ferber, Jain, and Zhao~\cite[\mbox{Theorem~1.2}]{FerberJainZhao2022} give a logarithmic bound of $\frac{1-c_H}{2}(\log 2)\,n^2$ nats with an absolute $0<c_H<1$ for all sufficiently large multiples of four. Our exponent $Cn^2/\log(3n)$ nats is $O(n^2/\log n)$ against their $\Omega(n^2)$ and therefore smaller for all sufficiently large multiples of four, though their unspecified $c_H$ and starting order preclude a numerical crossover.
\end{remark}

Direct counting under the per-row cap gives $O_K(tn)$ nats by signed compositions, so it is smaller in order when $t=o(n/\log n)$ and Theorem~\ref{thm:hadamard-multiscale-count} is smaller in order when $t/(n/\log n)\to\infty$. For $K=1$, recording every row in the signed-composition catalogue of Step~4 gives the finite direct bound $(2^n\binom{2n}{n})^t$; with $C_2(1)=79\,386$ from Remark~\ref{rem:multiscale-constant}, the multiscale bound is strictly smaller once $t > 79\,386\,n^2/(\log(3n)\log(2^n\binom{2n}{n}))$, provided that this threshold is less than $n$ (since $\log(2^n\binom{2n}{n})\le 3n\log 2$, it is at least $(79\,386/(3\log 2))\,n/\log(3n)$).

\subsection{The trace cap at a single scale}
\label{subsec:single-scale}
\label{subsec:single-scale-proof}

Without a per-row cap, the multiscale argument no longer applies and a single-scale count replaces it under the weaker trace cap $\tr G \le K^2 n^2$. Theorem~\ref{thm:hadamard-multiscale-count} gives the stronger rate $O_K(n^2/\log(3n))$ for sign matrices and under the per-row cap; the second and third clauses below record what the single-scale method yields directly.

\begin{theorem}[The single-scale bound]
\label{thm:integer-gram-subquadratic}
For every $K \ge 1$ there is a constant $C_1(K) > 0$ with the following property. Let $n \ge 2$ and $1 \le t \le n$, and let $G \in \Z^{t\times t}$ be symmetric with $0 \le \tr G \le K^2 n^2$. Then
\[
 \log \max\bigl(1, |\mathcal A(G; t, n)|\bigr) \le C_1(K) \frac{n^2 \bigl(\log\log(3+n)\bigr)^2}{\log(3+n)}.
\]
One factor of $\log\log(3+\nobreak n)$ is removed for sign matrices:
\[
 \log \max\bigl(1, |\mathcal A(G; t, n) \cap \{\pm 1\}^{t\times n}|\bigr) \le C_1(K) \frac{n^2 \log\log(3+n)}{\log(3+n)},
\]
and if moreover $\max_i G_{ii} \le K^2 n$, the same bound holds for $\log \max(1, |\mathcal A(G; t, n)|)$.
\end{theorem}

\begin{proof}
We record the anchors at one scale and use the resulting lattices to
encode the remaining rows by their projections. If the realization set
is nonempty, fix a realization with rows $a_1,\dots,a_t$ and take $n$
sufficiently large. The trace cap bounds the entries at smaller widths,
so increasing $C_1(K)$ covers those widths uniformly in $t$ and $G$.

\proofstep{Step 1 (A small set of anchors suffices)}
Set
\[
 L := \log(3+n), \qquad \ell := \log L, \qquad R := L^2, \qquad w := \frac{L}{10}, \qquad b_0 := \left\lfloor \frac{L}{10\ell} \right\rfloor.
\]
For the sufficiently large widths under consideration $b_0\ge1$. Starting from $S=\varnothing$, greedily append the least index $i \notin S$ for which the rank drop is at least $b_0$ or the potential rise is greater than $w$:
\[
 k_i := \dim U(W_S) - \dim U(W_S \cap a_i^\perp) \ge b_0 \quad\text{or}\quad d_i := P_R(U(W_S \cap a_i^\perp)) - P_R(U(W_S)) > w,
\]
repeating until no such index $i$ remains. By nesting of the minimizers, every step either decreases $\dim U(W_S) \in \{0,\dots,n\}$ by at least $b_0$ or increases $P_R(U(W_S)) \in [-\nobreak n\log R, 0]$ by more than $w$. Therefore the final list $S$ of anchors has length
\begin{equation}
\label{eq:single-scale-anchors}
 |S| \le \left\lfloor \frac{n}{b_0} \right\rfloor + \left\lfloor \frac{n\log R}{w} \right\rfloor + 1 = O\!\left(\frac{n\log\log(3+n)}{\log(3+n)}\right).
\end{equation}

\proofstep{Step 2 (The projections have short catalogues)}
Fix $S$ and the anchor rows $(a_j)_{j \in S}$, and put $W=W_S$ and
$U=U(W_S)$. As in Step~3 of the proof of
Theorem~\ref{thm:hadamard-multiscale-count}, each remaining row $a_i$
($i\notin S$) splits along $W^\perp$, $W\cap U^\perp$ and $U$. The trace
cap controls the sum of the squared norms in the last two components.
\begin{enumerate}
\item On $W^\perp$, the projection $\pi_{W^\perp}(a_i) = (A_S)^+ G_{S,i}$ is uniquely determined by $G$ and $(a_j)_{j\in S}$.
\item On $W \cap U^\perp$, choosing any fixed deterministic representative $z_0 \in \Z^n$ with $A_S z_0 = G_{S,i}$ (existence follows from $a_i \in \Z^n$) shows that $\pi_{W\cap U^\perp}(a_i)$ lies in the fixed translate $\pi_{W\cap U^\perp}(z_0) + Q$ inside $W \cap U^\perp$, and the squared norms satisfy $\sum_{u=1}^t \|\pi_{W\cap U^\perp}(a_u)\|_2^2 \le \tr G \le K^2 n^2$. If $W \cap U^\perp = \{0\}$, there is only one choice; otherwise $R^{-1} Q$ is weakly stable of rank at most $n$. Put $x_i := R^{-1}\pi_{W\cap U^\perp}(z_0)$ and $v_i := R^{-1}\pi_{W\cap U^\perp}(a_i) \in x_i + R^{-1} Q$, with $\sigma = 10(\log n +\nobreak 2)$. By Poisson summation and~\cite[\mbox{Theorem~1.2}]{RegevStephensDavidowitz2024}, each translate has Gaussian mass $\rho_{1/\sigma}(x_i +\nobreak R^{-1} Q) \le \rho_{1/\sigma}(R^{-1} Q) \le 3/2$, with $v_i$ contributing $e^{-\pi\sigma^2\|v_i\|_2^2}$. The product of those masses contains, for each tuple with total projected squared norm at most $\tr G$, the term $\prod_i e^{-\pi\sigma^2\|v_i\|_2^2} \ge e^{-\pi\sigma^2 \tr G/R^2}$, so the number of admissible tuples of $(W\cap\nobreak U^\perp)$-components across all $t \le n$ rows is at most
\[
 \left(\frac{3}{2}\right)^t \exp\!\left(\frac{\pi \sigma^2 \tr G}{R^2}\right) = \exp\!\left(O_K\!\left(\frac{n^2}{L^2}\right)\right) = \exp\!\left(o_K\!\left(\frac{n^2 \ell}{L}\right)\right).
\]
\item On $U$, write $W_{S\cup\{i\}} := W_S \cap a_i^\perp$. By nesting of the minimizers, $U(W_{S\cup\{i\}}) \subseteq U$ (and $U(W_{S\cup\{i\}}) \subseteq W_{S\cup\{i\}} \subseteq a_i^\perp$, so $\pi_U(a_i) \in U \cap U(W_{S\cup\{i\}})^\perp$). The projection lies in $\Lambda(U)^*$ because $a_i\cdot v\in\Z$ for each $v\in\Lambda(U)$. Because $i \notin S$ fails the greedy selection condition for the final list $S$ (so $k_i < b_0$ and $d_i \le w$), $f_i := R \pi_U(a_i)$ lies in $\Lambda_{\mathrm{dual}} \cap (U \cap\nobreak U(W_{S\cup\{i\}})^\perp)$, a sublattice of rank $k_i < b_0$ and (by dual coarea) covolume $\exp(d_i) \le e^w$. If $k_i=0$, then $f_i=0$ and there is one choice. For $k_i\ge1$, the successive minima $\lambda_1\le\dots\le\lambda_{k_i}$ of this sublattice satisfy $\lambda_1\ge1$ by weak stability of $\Lambda_{\mathrm{dual}}$, so Minkowski's second theorem for the Euclidean unit ball (whose volume is at least $(2/\sqrt{k_i})^{k_i}$) yields $\lambda_{k_i}\le\prod_{j=1}^{k_i}\lambda_j\le k_i^{k_i/2}\exp(d_i)\le k_i^{k_i/2}e^w$. Thus the sublattice has $k_i$ linearly independent vectors of norm at most $r_0 := e^w b_0^{b_0/2} = \exp((3/20+\nobreak o(1))L)$, spanning its real span. Since $\Lambda_{\mathrm{dual}}$ is a single fixed weakly stable lattice, reverse Minkowski~\cite[\mbox{Theorem~1.2}]{RegevStephensDavidowitz2024} gives
\[
 |\Lambda_{\mathrm{dual}} \cap \mathcal{B}(0, r_0)| \le \exp\bigl(O(r_0^2 \log^2 n)\bigr) \le \exp\bigl(n^{3/10 + o(1)}\bigr).
\]
List the real spans of up to $b_0-1$ short vectors, including the zero span, so the choice of span also specifies its rank. There are at most $\exp(n^{3/10+o(1)}b_0)=\exp(o(n^{2/5}))$ choices for the $k_i$-dimensional supporting subspace of $f_i$, and within each such subspace at most $(1 +\nobreak 2R K n)^{b_0}$ points of $\Lambda_{\mathrm{dual}} \cap \mathcal{B}(0, R K n)$ (as $\lambda_1(\Lambda_{\mathrm{dual}}) \ge 1$), yielding at most
\[
 \exp\bigl(o(n^{2/5})\bigr) (1 + 2 R K n)^{b_0} = \exp\bigl(o(n^{2/5})\bigr)
\]
choices per row, and hence $\exp(O_K(n^{7/5}))$ choices across all $t \le n$ rows.
\end{enumerate}

\proofstep{Step 3 (Count the anchor indices and values)}
By~\eqref{eq:single-scale-anchors}, the anchor tuple has length $s := |S| \le s_{\max} := \lfloor n/b_0 \rfloor + \lfloor n\log R / w \rfloor + 1 = O(n\ell/L)$. Summing over $0 \le s \le s_{\max}$, there are at most $\sum_{s=0}^{s_{\max}} t^s \le (s_{\max}+\nobreak1)n^{s_{\max}} = \exp(O(n\ell))$ ordered anchor index tuples $S$. For fixed $s = |S|$, when $s = 0$ ($S = \varnothing$) the anchor value catalogue has size $1$; for $1 \le s \le s_{\max}$, the $sn$ integer entries of $(a_j)_{j \in S}$ have joint squared $\ell_2$-norm at most $\tr G$, so by Cauchy--Schwarz their $\ell_1$-norm is an integer at most $\lfloor \sqrt{s n \tr G} \rfloor$. Counting signed compositions (an integer vector of length $sn$ is determined by its sign pattern, at most $2^{sn}$ choices, and the vector of its absolute values, nonnegative integers whose sum is at most $\lfloor \sqrt{s n \tr G} \rfloor$ here, at most $\binom{sn + \lfloor \sqrt{s n \tr G} \rfloor}{sn}$ choices) and using monotonicity of $s \mapsto s\log(2 +\nobreak \sqrt{\tr G/(sn)})$ on $(0,\infty)$ gives, after summing over $0 \le s \le s_{\max}$, a total anchor value catalogue of size at most
\begin{multline*}
 1 + \sum_{s=1}^{s_{\max}} 2^{s n} \binom{s n + \lfloor \sqrt{s n \tr G} \rfloor}{s n} \le 1 + \sum_{s=1}^{s_{\max}} \exp\!\left(O\!\left(s n \log\!\left(2 + \sqrt{\frac{\tr G}{s n}}\right)\right)\right) \\*
 = \exp\!\left(O_K\!\left(\frac{n^2 \ell^2}{L}\right)\right).
\end{multline*}
Under the sign restriction $A \in \{\pm\nobreak 1\}^{t\times n}$, the value catalogue summed over $0 \le s \le s_{\max}$ drops to
\[
 \sum_{s=0}^{s_{\max}} 2^{s n} = \exp\!\left(O\!\left(\frac{n^2 \ell}{L}\right)\right).
\]
Under the per-row cap $\max_i G_{ii} \le K^2 n$, the $s=0$ catalogue has size $1$ and for $1 \le s \le s_{\max}$ the squared norms of the anchor rows sum to at most $s K^2 n$, so the $\ell_1$-norm is at most $\lfloor K s n \rfloor$ and summing over $0 \le s \le s_{\max}$ yields size at most
\[
 1 + \sum_{s=1}^{s_{\max}} 2^{s n}\binom{s n + \lfloor K s n \rfloor}{s n} = \exp\bigl(O_K(s_{\max} n)\bigr) = \exp\!\left(O_K\!\left(\frac{n^2\ell}{L}\right)\right).
\]
Multiplying the anchor index bound and the projection bounds by the general, the sign, or the per-row value catalogue gives the three bounds of the statement, each with a constant that depends only on $K$.
\end{proof}

Both Theorems~\ref{thm:hadamard-multiscale-count} and~\ref{thm:integer-gram-subquadratic} extend directly across several boundary domains. Any realized Gram is symmetric with nonnegative trace, so asymmetric or negative-trace targets have no realizations. For $0\le K<1$, we have $K^2n\le n$ and $K^2n^2\le n^2$, so the bounds at $K=1$ apply. At $n=1$ in Theorem~\ref{thm:integer-gram-subquadratic}, $\log\log 4>0$, and a single row of prescribed squared norm has at most two integer realizations, so enlarging $C_1(K)$ covers width one uniformly. For sign matrices with $1\le t\le n$, every nonempty realization set has $\tr G=tn\le n^2$, so the sign bound of Theorem~\ref{thm:integer-gram-subquadratic} holds for every $G$ with the absolute constant $C_1(1)$. At any positive height $t$, including $t>n$, if a realizable $G$ has rank zero then each row has squared norm zero and the zero matrix is the unique realization; if $1\le r:=\rank G\le n$, then restriction to a fixed row basis is injective because $G$ determines which rows form a basis and fixes the coefficients of the other rows in that basis. The basis Gram inherits any per-row cap and has nonnegative trace at most $\tr G$ (and trace $rn\le n^2$ for signs), so Theorems~\ref{thm:hadamard-multiscale-count} and~\ref{thm:integer-gram-subquadratic} (with the width-one extension if $n=1$) apply to it.

For the per-row cap, Theorem~\ref{thm:hadamard-multiscale-count} saves a factor of order $\log\log n$ in the logarithm over Theorem~\ref{thm:integer-gram-subquadratic}. Write $L=\log(3+n)$ and $\ell=\log L$. For integer matrices under the trace cap, signed compositions give a direct log bound of order $O_K(tn\log(2+\nobreak\sqrt{n/t}))$, which matches $n^2\ell^2/L$ at $t\asymp n\ell/L$; thus the direct bound is smaller in order when $t/(n\ell/L)\to0$ (in particular at fixed height), and Theorem~\ref{thm:integer-gram-subquadratic} is smaller in order when $t/(n\ell/L)\to\infty$.

\subsection{Cyclotomic Grams and other counting applications}
\label{subsec:butson}

Theorem~\ref{thm:hadamard-multiscale-count} transfers to Butson Hadamard matrices and to prescribed Grams over $\Z[\zeta_q]$, where $\zeta_q=e^{2\pi i/q}$ and $\mu_q$ is the set of all $q$-th roots of unity. The proof embeds $\Z[\zeta_q]$ linearly into an integer lattice so that dot products of images are a fixed multiple of the trace form; a rational $LDL^{\mathsf T}$ factorization and Lagrange's four-square theorem give the embedding.

\begin{theorem}[Butson Hadamard matrices and Gram matrices over $\Z\lbrack\zeta_q\rbrack$]
\label{thm:butson-cyclotomic-count}
Let $q \ge 1$ be an integer, let $\mathcal O = \Z[\zeta_q]$, a free $\Z$-module of rank $\varphi(q)$, and write $\operatorname{Tr}$ for the trace from $\Q(\zeta_q)$ to $\Q$. For every $K \ge 1$ there is a constant $C_3(q, K) > 0$ such that for every $n \ge 2$, every $1 \le t \le n$ and every Hermitian $G \in \mathcal O^{t\times t}$ with $\operatorname{Tr}(G_{ii}) \le K^2 n$ for every $i$,
\[
 \log \max\bigl(1, |\{A \in \mathcal O^{t\times n} : A A^* = G\}|\bigr) \le C_3(q, K) \frac{n^2}{\log(3n)}.
\]
In particular, for every $q \ge 2$ there is a constant $C_{\mathrm B}(q) > 0$ such that for every $n \ge 2$ the number $\BH(n, q) := |\{H \in\nobreak \mu_q^{n\times n} : H H^* =\nobreak nI_n\}|$ of Butson Hadamard matrices satisfies
\[
 \log \max\bigl(1, \BH(n, q)\bigr) \le C_{\mathrm B}(q) \frac{n^2}{\log(3n)}.
\]
\end{theorem}

\begin{proof}
Fix a $\Z$-basis $(e_1,\dots,e_{\varphi(q)})$ of $\mathcal O = \Z[\zeta_q]$, and form the symmetric positive definite rational matrix $M=(\operatorname{Tr}(e_a \overline{e_b}))_{a,b}$. Its rational $LDL^{\mathsf T}$ factorization $M = L \operatorname{diag}(\delta_1,\dots,\delta_{\varphi(q)}) L^{\mathsf T}$ ($\delta_a = u_a/v_a \in \Q_{>0}$) together with Lagrange's four-square theorem $u_a v_a = \sum_{r=1}^4 s_{a,r}^2$ and a common positive integer $D_0$ clearing the denominators of all $(L^{\mathsf T})_{ab}/v_a$ yields an injective $\Z$-linear embedding $j : \mathcal O \hookrightarrow \Z^{s'}$ ($s' = 4\varphi(q)$), given for $x = \sum_b x_b e_b$ by $j(x)_{a,r} := \frac{D_0 s_{a,r}}{v_a}\sum_b (L^{\mathsf T})_{ab} x_b$, obeying
\[
 j(x) \cdot j(y) = D_0^2 \operatorname{Tr}(x\bar y) \qquad \forall x, y \in \mathcal O.
\]
Map each $A \in \mathcal O^{t\times n}$ row-wise to $\widetilde A \in \Z^{t\times s' n}$ with row $i$ equal to $(j(A_{i1}), \dots, j(A_{in}))$. Then $A \mapsto \widetilde A$ is injective, and whenever $AA^* = G$ the Gram matrix $\widetilde G := \widetilde A \widetilde A^{\mathsf T} \in \Z^{t\times t}$ is uniquely determined by $G$ via $\widetilde G_{i\ell} = \sum_{c=1}^n j(A_{ic})\cdot j(A_{\ell c}) = D_0^2 \operatorname{Tr}(G_{i\ell})$, with squared row norms $\widetilde G_{ii} = D_0^2 \operatorname{Tr}(G_{ii}) \le D_0^2 K^2 n \le (D_0 K)^2 (s' n)$. Since $1 \le t \le n \le s' n = 4\varphi(q)n$, Theorem~\ref{thm:hadamard-multiscale-count} with $s' n$ columns bounds $|\{\widetilde A \in\nobreak \Z^{t\times s'n} : \widetilde A \widetilde A^{\mathsf T} =\nobreak \widetilde G\}| \le \exp(C_2(\max(1, D_0 K)) (4\varphi(q)n)^2/\log(3n)) = \exp(C_3(q, K)\,n^2/\log(3n))$ with $C_3(q, K) := 16\varphi(q)^2 C_2(\max(1, D_0 K))$. The basis, and with it $D_0$, depends only on $q$, so $C_3(q, K)$ depends only on $q$ and $K$ and not on $n$, $t$ or $G$. Since $A \mapsto \widetilde A$ is injective, the number of $A \in \mathcal O^{t\times n}$ with $AA^* = G$ is at most this bound. For $\BH(n,q)$, every $H \in \mu_q^{n\times n}$ lies in $\mathcal O^{n\times n}$ with $HH^* = nI_n$ and $\operatorname{Tr}(n) = \varphi(q)n$, so taking $K=\sqrt{\varphi(q)}$, $t=n$, and $G=nI_n$ gives the second bound with $C_{\mathrm B}(q):=C_3(q,\sqrt{\varphi(q)})$.
\end{proof}

The proof of Theorem~\ref{thm:butson-cyclotomic-count} also covers $n=1$ and $0\le K<1$ (using $\max(1,D_0K)$ in the integer bound), and at heights $t>n$ the same row-basis reduction applies (with rank zero forcing $\operatorname{Tr}(G_{ii})=0$ and the unique zero realization). For any finite alphabet $\mathcal D \subset \mathcal O$ of size $a\ge2$, Theorem~\ref{thm:butson-cyclotomic-count} bounds $\{A\in\mathcal D^{t\times n}:AA^*=G\}$ directly as a subset of $\mathcal O^{t\times n}$. By contrast, choosing rows in order places a row whose inner products with $s$ linearly independent earlier rows are prescribed in an affine subspace of $\C^n$ of dimension $n-s$, which holds at most $a^{n-s}$ vectors over $\mathcal D$ because some $n-s$ coordinates determine its points. Since the Hermitian Gram selects a row basis and fixes the remaining rows in that basis, a Gram of rank $r$ has at most $a^{rn-r(r-1)/2}$ realizations over $\mathcal D$. When the rows are independent ($r=t\le n$), this direct bound is at least $a^{tn/2}$, so Theorem~\ref{thm:butson-cyclotomic-count} improves on it in order whenever $t\log a = \omega(n/\log n)$. For each fixed $q\ge2$, the direct count gives $\BH(n,q)\le q^{n(n+1)/2}$, whose logarithm $\frac{1}{2}n(n+1)\log q$ is $\Omega(n^2\log q)$, whereas Theorem~\ref{thm:butson-cyclotomic-count} gives $O_q(n^2/\log n) = o_q(n^2\log q)$.

A $p$-ary Legendre pair of length $m\ge2$, for an odd prime $p$, gives a Butson Hadamard matrix of order $2m+2$ over the $2p$-th roots of unity by Kotsireas, Liu, and Winterhof~\cite[\mbox{Corollary~6}]{KotsireasLiuWinterhof2026}. Their ternary pair of length $32$ gives order $66$ over sixth roots~\cite[\mbox{\S~4.4}]{KotsireasLiuWinterhof2026}. Theorem~\ref{thm:butson-cyclotomic-count} bounds the number of Butson matrices over those roots, including the matrices from this construction.

Over the ternary alphabet $\{-\nobreak1, 0, 1\}$, two immediate specializations of Theorem~\ref{thm:hadamard-multiscale-count} are $n \times n$ weighing matrices of weight $k$ ($A \in \{0, \pm\nobreak 1\}^{n\times n}$ with $A A^{\mathsf T} = kI_n$, so with $k$ nonzero entries per row) and $n \times n$ conference matrices ($C \in \{0, \pm\nobreak 1\}^{n\times n}$ with zero diagonal and $C C^{\mathsf T} = (n-\nobreak1)I_n$). For $n \ge 1$ and every nonnegative integer $k$, these families lie in the sets of ternary realizations of $kI_n$ and $(n-\nobreak1)I_n$, respectively, and the weighing-matrix family is empty if $k>n$. The weighing-matrix count $M$ satisfies $\log\max\{1,M\}=O(n^2/\log(3n))$ with an absolute implied constant. The conference-matrix count satisfies the same bound.

For $v\ge2$, a constant-Gram incidence matrix here is a matrix $N \in \{0,1\}^{v \times v}$ whose Gram matrix is $N N^{\mathsf T} = (k -\nobreak \lambda)I_v + \lambda J_v$ for some $k,\lambda \in \{0,\ldots,v\}$, where $J_v$ is the all-ones matrix. Each of its rows has squared norm $k \le v$, so summing Theorem~\ref{thm:hadamard-multiscale-count} over the $(v+\nobreak1)^2$ possible pairs bounds the base-two logarithm of the number of these matrices by $O(v^2/\log v)$.

A point-labelled symmetric $2$-$(v,k,\lambda)$ design here is an unordered set of $v$ distinct blocks of size $k$ on a fixed labelled set of $v$ points, with $v \ge 2$, $k\ge2$, such that each pair of distinct points lies in exactly $\lambda$ blocks. Counting pairs through a point shows that each point occurs in $\lambda(v-\nobreak1)/(k-\nobreak1)$ blocks, and counting incidences then shows that each point occurs in $k$ blocks. Thus $\lambda(v-\nobreak1)=k(k-\nobreak1)>0$. Taking points as rows and blocks as columns, in lexicographic order by their sets of point labels, gives an incidence matrix that determines the blocks, so if $M_v$ counts these designs over all allowed $k,\lambda$, the bound for incidence matrices gives $\log_2\max\{1,M_v\}=O(v^2/\log v)$.

\section{Sharpness for singular and orthogonal Grams}
\label{sec:sharpness}

The exponent $n^2/\log n$ in Theorem~\ref{thm:hadamard-multiscale-count} cannot be lowered for general prescribed Grams. Section~\ref{subsec:singular-grams} attains it with square sign matrices whose Grams are singular, and Section~\ref{subsec:partial-hadamard} with partial Hadamard matrices of height of order $n/\log n$.

\subsection{Singular Grams and the trace cap}
\label{subsec:singular-grams}

\begin{proposition}[Singular Grams with many sign realizations, and the trace cap]
\label{prop:gram-sharpness-block}
There is an absolute constant $c_0 > 0$ such that the following two statements hold for every sufficiently large integer $n$.
\begin{enumerate}
\item Put $b := \lceil \log_2 n \rceil$, $m := n - b$ and $r := \lfloor 2m / \log_2 m \rfloor$. There are a matrix $F \in \{\pm\nobreak 1\}^{n\times b}$ with distinct rows, a row-selection matrix $P \in \{0,1\}^{n\times r}$ (each row has exactly one $1$, and each column at least one), and $G_0 = A_0 A_0^{\mathsf T}$ for some $A_0 \in \{\pm\nobreak 1\}^{r\times m}$, such that the symmetric matrix $G := FF^{\mathsf T} + PG_0P^{\mathsf T} \in \Z^{n\times n}$ is singular, has rank at most $n/(c_0\log n)$, and satisfies
\[
 \bigl|\{H = [F \mid PA] : A \in \{\pm 1\}^{r\times m},\; H H^{\mathsf T} = G\}\bigr| \ge 2^{c_0 n^2 / \log n};
\]
every such $H$ has distinct rows.
\item Put $s := \lfloor n\log\log n/(4\log n) \rfloor$. There is a symmetric $G_0 \in \Z^{s\times s}$ such that $G := \operatorname{diag}(G_0, 0_{n-s}) \in \Z^{n\times n}$ has rank $s < n$ and $\tr G \le n^2$, and
\[
 |\mathcal A(G; n, n)| \ge \exp\!\left(\frac{n^2(\log\log n)^2}{80\log n}\right).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
\proofstep{Part 1 (Many sign matrices share a singular Gram)}
Draw $A \in \{\pm\nobreak 1\}^{r \times m}$ uniformly at random. Each of the $\binom{r}{2}$ strictly upper-triangular entries of $A A^{\mathsf T}$ is a sum of $m$ independent Rademacher signs, while every diagonal entry equals $m$. By Hoeffding's inequality and a union bound over $\binom{r}{2} < r^2$ pairs, all but an $o(1)$ fraction of matrices $A \in \{\pm\nobreak 1\}^{r\times m}$ satisfy $|(A A^{\mathsf T})_{uv}| \le C\sqrt{m\log m}$ for all $u \ne v$ (for an absolute constant $C > 0$). The base-two logarithm of the number of such Gram matrices $A A^{\mathsf T}$ is at most
\[
 \binom{r}{2}\!\left(\frac{1}{2}\log_2 m + O(\log\log m)\right) = (1 + o(1))\frac{m^2}{\log_2 m},
\]
whereas the base-two logarithm of the number of eligible matrices $A$ is $r m - o(1) = (2 -\nobreak o(1)) m^2 / \log_2 m$. By the pigeonhole principle, at least one $r \times r$ Gram matrix $G_0$ is realized by at least $2^{(1-o(1)) m^2/\log_2 m}$ distinct matrices $A \in \{\pm\nobreak 1\}^{r\times m}$. Since $m = n - O(\log n)$, we have $m^2/\log_2 m = (\log 2 +\nobreak o(1))\,n^2/\log n$, so this number is at least $2^{n^2/(2\log n)}$ for every sufficiently large $n$. Choose any $F \in \{\pm\nobreak 1\}^{n\times b}$ with $n$ distinct rows and a row-selection matrix $P \in \{0,1\}^{n\times r}$ with at least one $1$ in each column. For every $A$ with $AA^{\mathsf T}=G_0$, the square sign matrix $H=[F\mid\nobreak PA]$ has distinct rows because its left block does. For every such choice of the two fixed blocks $F$ and $P$, the matrices have the same singular Gram
\[
 H H^{\mathsf T} = FF^{\mathsf T} + P G_0 P^{\mathsf T} = G, \qquad \rank(G) \le b + r,
\]
and $A$ is uniquely recovered from $H$ by selecting one row per column index of $P$. Here $b = O(\log n)$ and $r \le 2m/\log_2 m = (2\log 2 +\nobreak o(1))\,n/\log n$, so $b + r \le 2n/\log n < n$ for every sufficiently large $n$. Hence $c_0 := 1/2$ gives both the rank bound and the lower bound of Part~(1), and $G$ is singular.

\proofstep{Part 2 (A trace cap permits larger counts)}
Put $s = \lfloor n\log\log n/(4\log n) \rfloor$, $E = \lfloor n^2 / s \rfloor$, and $L = \lfloor \sqrt{E/n} \rfloor \sim \sqrt{n/s}$. Pigeonholing $[-\nobreak L, L]^n \cap \Z^n$ by $\|x\|_2^2 \in \{0,\dots,E\}$ selects a level $E_0 \le E$ whose set
\[
 S_0=\{x\in[-L,L]^n\cap\Z^n:\|x\|_2^2=E_0\}
\]
has $|S_0|\ge (E+\nobreak1)^{-1}(2L+\nobreak1)^n = \exp((1/2-\nobreak o(1))n\log\log n)$ vectors (so $E_0 \ge 1$ for $n$ large). Any $j$-dimensional subspace $V_j \subset \R^n$ ($0 \le j < s$) admits $j$ linearly independent coordinate projections, whence $|S_0 \cap V_j| \le |[-\nobreak L,L]^n \cap \Z^n \cap V_j| \le (2L+\nobreak1)^j \le (2L+\nobreak1)^{s-1} = \exp(O(n(\log\log n)^2/\log n))$. In every dependent tuple, a first dependent row follows an independent prefix of some length $0\le j<s$ and lies in the span of that prefix, so summing over $j$ shows that the fraction of dependent $s$-tuples in $S_0^s$ is at most $s(2L+\nobreak1)^{s-1}/|S_0| = o(1)$, leaving a subset $S_0^{(s,\mathrm{ind})} \subseteq S_0^s$ of linearly independent $s$-tuples of size
\[
 |S_0^{(s,\mathrm{ind})}| \ge (1 - o(1))|S_0|^s = \exp\!\left(\Bigl(\frac{1}{8} - o(1)\Bigr)\frac{n^2(\log\log n)^2}{\log n}\right).
\]
For every $A \in S_0^{(s,\mathrm{ind})}$, $\rank(A) = s$ forces $\rank(A A^{\mathsf T}) = s$; the diagonal is fixed at $E_0$ and, by Cauchy--Schwarz, each independent off-diagonal entry is an integer between $-E_0$ and $E_0$, so there are at most
\[
 (2E_0+1)^{\binom{s}{2}} \le \exp\!\left(\Bigl(\frac{1}{32} + o(1)\Bigr)\frac{n^2(\log\log n)^2}{\log n}\right)
\]
distinct $s\times s$ Grams, since $s\sim n\log\log n/(4\log n)$ and $\log(2E_0+1)\le(1+o(1))\log n$, so multiplying by $\binom{s}{2}\sim s^2/2$ gives the coefficient $1/32$.
With $X := n^2(\log\log n)^2/\log n$, by pigeonhole some rank-$s$ Gram $G_0$ is realized by at least $\exp((1/8 -\nobreak 1/32 -\nobreak o(1))X) = \exp((3/32 -\nobreak o(1))X)$ matrices $A$, and since $3/32 > 1/80$, this number is at least $\exp(X/80)$ for every sufficiently large $n$. Padding each realization with $n - s$ zero rows is injective and yields square $n \times n$ integer matrices with common Gram $G = \operatorname{diag}(G_0, 0_{n-s})$, of exact rank $s < n$ and with $\tr G = s E_0 \le sE \le n^2$.
\end{proof}

For every fixed $K\ge1$, the example in Part~(2) meets the trace cap $\tr G\le K^2n^2$. Thus the factor $(\log\log n)^2$ in the trace-cap bound of Theorem~\ref{thm:integer-gram-subquadratic} is sharp.

\subsection{Sharpness for orthogonal rows}
\label{subsec:partial-hadamard}

Recall that the $t\times n$ partial Hadamard matrices form the set $\mathcal H(t, n) := \{A \in\nobreak \{\pm\nobreak 1\}^{t\times n} : A A^{\mathsf T} =\nobreak n I_t\}$, and $H(t,n):=|\mathcal H(t,n)|$, for positive integers $t,n$. For $4\mid n$ and heights up to $c_*n/\log n$, Theorem~\ref{thm:partial-hadamard-count} below gives the lower bound $H(t,n)\ge 2^{-O(t+t^3/n)}2^{tn}(8/(\pi n))^{t(t-1)/4}$. At $t=\lfloor cn/\log n\rfloor$ this gives $\log H(t,n)=\Omega(n^2/\log n)$, matching the order of the upper bound in Theorem~\ref{thm:hadamard-multiscale-count}. We prove the lower bound via a stopped row-by-row process (Lemmas~\ref{lem:good-extension-count} and~\ref{lem:stopped-process-survival}) before establishing Theorem~\ref{thm:partial-hadamard-count} and comparing it with smaller-height asymptotics in Remark~\ref{rem:partial-hadamard-literature}.

\subsection*{The stopped row process}
For height one, $H(1,n)=2^n$. For larger target heights, the process in Lemma~\ref{lem:stopped-process-survival} starts with the row $1_n$ and stops when a prefix fails either goodness condition below. At a good prefix $A^{(k)}$, choose the next row uniformly among the orthogonal sign vectors, of which Lemma~\ref{lem:good-extension-count} gives at least $L_k>0$. A surviving matrix has probability at most $\prod_{k<t}L_k^{-1}$, so survival with probability at least $1/2$ gives at least $2^{n-1}\prod_{k<t}L_k$ labelled matrices after restoring the $2^n$ choices of first row.

Lin~\cite[\mbox{Lemmas~3.1, 4.1 and~4.2}]{Lin2026} writes the extension count of a fixed $k$-row prefix as a $k$-dimensional Fourier integral, which is periodic under the lattice $\Lambda_k$ below when $4\mid n$, in place of the $\binom{t}{2}$-dimensional integral of de Launey and Levin~\cite[\mbox{\S1, Eq.~(3)}]{deLauneyLevin2010}. For $k<t$, $4\mid n$ and $n\ge 20000\,t^2\log(2\pi n)$, Lin evaluates the integral for prefixes that pass his far-field test, which controls the part away from the origin. His failure probability for a uniform $k\times n$ sign matrix is at most $(P+1)(200k^2)^k e^{-n/1024}$, where $P$ is the number of shells in his test~\cite[\mbox{Definition~6.7, Lemma~6.8 and Proposition~7.1}]{Lin2026}.

Here the first goodness condition below controls the columns with large phases near the origin, and the second suppresses the integral farther away. We bound this integral for each good prefix and use the resulting moment bounds to show that the row process keeps both conditions through height $t$ with probability at least $1/2$. The target height $t$ fixes the column-set cutoff $S_{\max}$ below. We choose $c_*$ sufficiently small and $n_1$ sufficiently large for the estimates below, with $c_*$ small enough also that $2\le t\le c_*n/\log n$ forces $n\ge n_1$.

Assume $4 \mid n$, $n\ge n_1$ and $1\le t\le c_*n/\log n$. Fix the absolute constants
\[
 \beta = \frac{1}{100}, \quad \kappa = 0.001, \quad C_0' = 300, \quad C_0 = 1200, \quad C_4 = 100\log(2.2) < 80,
\]
together with $r_k = C_0'\sqrt{k/n}$, $r_{\log, k} = C_0\sqrt{k\log n / n}$, and $S_{\max} = \lfloor (16/\pi^2) C_0^2 t \log n \rfloor$. Define the period lattice $\Lambda_k := \{(\pi/2)m : m \in \Z^k,\, \sum_{a=1}^k m_a\text{ even}\}$ (the Fourier integrand in Lemma~\ref{lem:good-extension-count} is $\Lambda_k$-periodic) with Voronoi cell $\mathcal F_k := \{\phi \in \R^k : \|\phi\|_2 \le \|\phi - z\|_2\text{ for all } z \in \Lambda_k\}$. Write $A^{(k)}_{:,S} \in \{\pm\nobreak 1\}^{k\times |S|}$ for the column submatrix of $A^{(k)}$ on $S \subseteq [n]$ and $x_S \in \R^S$ for the restriction of $x \in \R^n$ to $S$; for each $1 \le s \le S_{\max}$ and $S \subset [n]$ with $|S| = s$, fix a maximal $1/2$-separated net $\mathcal N_S \subset \mathbb S^{s-1}$ with $|\mathcal N_S|\le5^s$. For a unit vector at which the operator norm is attained, a net point within $1/2$ has image of norm at least half the operator norm, by the triangle inequality. Hence $\|A^{(k)}_{:,S}\|_{\mathrm{op}}^2 \le 4\max_{v \in \mathcal N_S} \|A^{(k)}_{:,S} v\|_2^2 \le 4s + 4\max_{v \in \mathcal N_S}\sum_{i=2}^k (x_S^{(i)}\cdot\nobreak v)^2$. For $k\ge2$, define the net sum by
\[
 \mathcal E(A^{(k)}) := \frac{1}{S_{\max}} \sum_{s=1}^{S_{\max}} \frac{1}{5^s \binom{n}{s}} \sum_{|S|=s} \sum_{v \in \mathcal N_S} \exp\!\left(\beta \sum_{i=2}^k (x_S^{(i)} \cdot v)^2\right),
\]
where $x^{(1)} = 1_n, x^{(2)}, \dots, x^{(k)}$ are the rows and $c_1,\dots,c_n \in \{\pm\nobreak 1\}^k$ are the columns of $A^{(k)} \in \mathcal H(k,n)$. Set $\mathcal E(A^{(1)})=1$. For the allowed $t$ and $n$ we have $1\le S_{\max}\le n$. Call $A^{(k)}$ \emph{good} if:
\begin{enumerate}
\item[(I1)] $\mathcal E(A^{(k)}) \le \exp((C_4 \beta +\nobreak 1)\max(t, 10))$;
\item[(I2)] $\Psi_k(\phi) := \sum_{j=1}^n \sin^2(c_j \cdot\nobreak \phi) \ge \kappa n \min(\|\phi\|_2^2, 1)$ for all $\phi \in \mathcal F_k$.
\end{enumerate}
Condition~(I1) implies a uniform operator-norm bound on small column subsets. For $k\ge2$, each positive term of the net sum is at most the whole sum. Dividing out its weight and taking logarithms bounds $\beta\sum_{i=2}^k (x_S^{(i)}\cdot v)^2$. The net estimate then gives
\[
\begin{gathered}
 \|A^{(k)}_{:,S}\|_{\mathrm{op}}^2 \le 4s + 4\beta^{-1}\!\left((C_4\beta + 1)\max(t,10) + \log S_{\max} + s\log 5 + \log\binom{n}{s}\right) \\
 \le C_6\bigl(\max(t,10) + s\log(en/s)\bigr) \le \frac{1}{2}n
\end{gathered}
\]
for an absolute constant $C_6$ depending only on $\beta$ and $C_4$, for all $1 \le |S| \le S_{\max}$ once $c_*$ is small and $n \ge n_1$ (using $\log S_{\max} \le \log n < s\log(en/s)$ and $s\log 5 \le 2s\log(en/s)$ for $S_{\max} < n/e$). For $k=1$ the only row gives $\|A^{(1)}_{:,S}\|_{\mathrm{op}}^2=s$, so the same bound holds.

\begin{lemma}[Extension counts and subgaussian bounds for good matrices]
\label{lem:good-extension-count}
Let $n \ge n_1$ with $4 \mid n$, let $1 \le k \le t \le c_* n / \log n$ with $c_* > 0$ sufficiently small and $n_1$ sufficiently large (both absolute constants), and let $A = A^{(k)} \in \mathcal H(k, n)$ have first row $x^{(1)} = 1_n$ and be good. Then:
\begin{enumerate}
\item there is a fixed absolute $C_{\mathrm{ext}}\ge1/2$ such that the number of sign vectors orthogonal to every row of $A$, $\operatorname{ext}(A) := |\{x \in\nobreak \{\pm\nobreak 1\}^n :\nobreak A x =\nobreak 0\}|$, satisfies
\[
 \operatorname{ext}(A) \ge \frac{6}{25}\,2^n\left(\frac{8}{\pi n}\right)^{k/2}\exp\!\left(-C_{\mathrm{ext}}\frac{k^2}{n}\right)=:L_k;
\]
\item for $x \sim \mathrm{Unif}(\{\pm\nobreak 1\}^n \cap\nobreak \ker A)$, every $v \in \R^n$ with $\|v\|_\infty \le 1$ satisfies
\[
 \E[e^{x\cdot v}]\le 3e^{\|v\|_2^2}.
\]
For every nonempty $S \subseteq [n]$ and every $v' \in \mathbb S^{|S|-1}$, we also have
\[
 \E[e^{\beta(x_S\cdot v')^2}]\le\mbox{$2.2=e^{C_4\beta}$}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\proofstep{Step 1 (The tilted integral folds onto the period cell)}
This step restates Lin's Fourier representation and lattice periodicity~\cite[\mbox{Lemmas~3.1, 4.1 and~4.2}]{Lin2026} with a tilt $e^{x\cdot v}$ and in the normalization $x^{(1)}=1_n$. For any $v \in \R^n$, orthogonality detection over $\phi \in [-\nobreak\pi, \pi]^k$ gives
\begin{align*}
 2^{-n} \sum_{x \in \{\pm 1\}^n} e^{x\cdot v}\mathbb{1}_{\{Ax=0\}}
 &= (2\pi)^{-k} \int_{[-\pi,\pi]^k} \prod_{j=1}^n \cos(c_j\cdot\phi - i v_j)\, d\phi \\*
 &= \frac{1}{2}\left(\frac{2}{\pi}\right)^k \int_{\mathcal F_k} \prod_{j=1}^n \cos(c_j\cdot\phi - i v_j)\, d\phi,
\end{align*}
where folding onto $\mathcal F_k$ uses $[\Lambda_k : 2\pi\Z^k] = 2^{2k-1}$~\cite[\mbox{Lemma~4.1}]{Lin2026} together with $\Lambda_k$-periodicity, which~\cite[\mbox{Lemma~4.2}]{Lin2026} proves for $v=0$. Shifting the real part of the argument of $\cos$ by an odd multiple of $\pi$ changes its sign, and by an even multiple leaves it unchanged, so for every $v$ it suffices that every $z = (\pi/2)m \in \Lambda_k$ ($\sum_{a=1}^k m_a$ even) obeys $c_j \cdot z \equiv 0 \pmod{\pi}$ and $\sum_{j=1}^n (c_j\cdot\nobreak z)/\pi \equiv 0 \pmod 2$. The first holds because every entry of $c_j$ is odd and $\sum_{a=1}^k m_a$ is even. Since $x^{(1)} = 1_n$ and $x^{(i)} \cdot 1_n = 0$ for $i \ge 2$, the sum equals $(n/2)m_1$, which is even as $4 \mid n$. Since the left-hand side is real, the same equality holds with the real part of the cosine product inside the integral over $\mathcal F_k$.

\proofstep{Step 2 (The major region supplies the main term)}
Put $M=\lceil\log_2 n\rceil$ and truncate the Taylor series of $-\log\cos x$
at $P_M(x)=\sum_{m=1}^M a_{2m}x^{2m}$. Taking the logarithm in Euler's product
\[
 \cos x=\prod_{\ell\ge0}\left(1-\frac{4x^2}{(2\ell+1)^2\pi^2}\right)
 \qquad (|x|<\pi/2)
\]
gives $a_2=1/2$ and
\[
 a_{2m}=\frac{1}{m}\left(\frac{2}{\pi}\right)^{2m}
 \sum_{\ell=0}^\infty(2\ell+1)^{-2m}
 \le\frac{\pi^2}{8m}\left(\frac{2}{\pi}\right)^{2m}.
\]
Then $P_M(x) \le -\log\cos x$ on $(-\nobreak\pi/2, \pi/2)$, $P_M''(x) \ge 1$ everywhere on $\R$, and $0 \le -\log\cos x-P_M(x)\le x^2/n^2$ for $|x|\le\pi/4$. Indeed, in this range $a_{2m}x^{2m}\le (1/2)x^2\,4^{-(m-1)}$, and the resulting geometric tail is at most $(2/3)x^2\,4^{-M}$. For any subset $S \subseteq [n]$ of size $0 \le s \le \lfloor K_1' k \rfloor \le S_{\max}$ ($K_1' := (16/\pi^2)(C_0')^2$), put $\Sigma_S^{-1} := nI_k - A_{:,S} A_{:,S}^{\mathsf T} = \sum_{j \notin S} c_j c_j^{\mathsf T} \succeq (n/2)I_k$ (by (I1)), and define
\[
 V_S^{(M)}(\phi) := \sum_{j \notin S} P_M(c_j\cdot\phi)
 = \frac{1}{2}\phi^{\mathsf T}\Sigma_S^{-1}\phi +
 \sum_{j \notin S}\left(P_M(c_j\cdot\phi) - \frac{1}{2}(c_j\cdot\phi)^2\right).
\]
The partition function and its probability measure are
\[
 Z_S := \int_{\R^k}e^{-V_S^{(M)}(\phi)}\,d\phi, \qquad
 d\mu_S^{(M)}(\phi) := Z_S^{-1}e^{-V_S^{(M)}(\phi)}\,d\phi.
\]
Here $\Sigma_S^{-1}$ is the Hessian $\nabla^2 V_S^{(M)}(0)$ at zero, and $P_M'' \ge 1$ yields $\nabla^2 V_S^{(M)}(\phi) \succeq \Sigma_S^{-1}$ everywhere on $\R^k$. The quadratic lower bound makes $Z_S$ finite and positive. In normalized coordinates $\tilde\phi := \Sigma_S^{-1/2}\phi$, write $\tilde V_S$ for the transformed Gibbs potential and $\tilde\mu_S$ for the transformed measure:
\[
 \tilde V_S(\tilde\phi):=V_S^{(M)}(\Sigma_S^{1/2}\tilde\phi),\qquad
 d\tilde\mu_S(\tilde\phi)=(\det\Sigma_S)^{1/2}Z_S^{-1}e^{-\tilde V_S(\tilde\phi)}\,d\tilde\phi .
\]
Since $\tilde V_S$ is smooth on $\R^k$ with $\nabla^2 \tilde V_S \succeq I_k$ everywhere, the diffusion generator $\mathcal L = \Delta - \nabla \tilde V_S \cdot \nabla$ satisfies $\Gamma_2 \ge \Gamma$ by~\cite[\mbox{Proposition~3}]{BakryEmery1985}. By the Bakry--\'Emery curvature-dimension criterion~\cite[\mbox{Corollaire~2, Eq.~(23), and Proposition~4}]{BakryEmery1985} with $\lambda=2$, the measure $\tilde\mu_S$ satisfies the logarithmic Sobolev inequality $\mathrm{LSI}(1)$, bounding the entropy of $f^2$ by twice the integral of $\|\nabla f\|_2^2$. Linearization gives the Poincar\'e inequality $\operatorname{Var}_{\tilde\mu_S}(h) \le \E_{\tilde\mu_S}[\|\nabla h\|_2^2]$, and Herbst's argument gives $\PP_{\tilde\mu_S}(g \ge\nobreak \E[g] +\nobreak u) \le e^{-u^2/(2L^2)}$ for every $u\ge0$ and every $L$-Lipschitz function $g(\tilde\phi)$ with $L>0$.

Define the major region $\mathcal G_A := \{\phi \in\nobreak \mathcal{B}(0,r_k) : |c_j\cdot\nobreak\phi| <\nobreak \pi/4\ \forall j \in\nobreak [n]\}$. The length $\lambda_1(\Lambda_k)$ of a shortest nonzero vector is at least $\pi/\sqrt{2}$~\cite[\mbox{Lemma~4.1}]{Lin2026}, so $\mathcal{B}(0,r_k) \subset \mathcal{B}(0,1) \subset \operatorname{int}(\mathcal F_k)$ for $c_*$ small. Under $\mu_\emptyset^{(M)}$ ($\Sigma_\emptyset = n^{-1}I_k$), symmetry gives $\E[\phi] = 0$, Poincar\'e gives $\E[\|\phi\|_2^2] \le k/n$, and $n^{-1/2}$-Lipschitzness of $\|\phi\|_2$ together with $\sqrt{k/n}$-Lipschitzness of $c_j \cdot \phi$ in $\tilde\phi$ yields
\[
 \mu_\emptyset^{(M)}\!\left(\|\phi\|_2 \ge 300\sqrt{\frac{k}{n}}\right) \le e^{-299^2 k/2} < \frac{1}{10}, \qquad
 \sum_{j=1}^n \mu_\emptyset^{(M)}\!\left(|c_j\cdot\phi| \ge \frac{\pi}{4}\right) \le 2n e^{-\pi^2 n/(32k)} < \frac{1}{10}
\]
for $c_*$ small and $n \ge n_1$. Thus $\mu_\emptyset^{(M)}(\mathcal G_A) \ge 4/5$, and
\[
 \int_{\mathcal G_A}\prod_{j=1}^n \cos(c_j\cdot\phi)\, d\phi \ge e^{-300^2 k/n^2}\frac45 Z_\emptyset\ge\frac12 Z_\emptyset.
\]
Here the sum of the Taylor errors is at most $n^{-2}\sum_j(c_j\cdot\phi)^2\le 300^2 k/n^2$ in the major region, and $e^{-300^2 k/n^2}\ge 1-300^2 k/n^2\ge3/4$ for $k\le n$ and $n\ge4\cdot300^2$.
Under $\gamma = \operatorname{Normal}(0, n^{-1}I_k)$, $c_j\cdot\phi \sim \operatorname{Normal}(0, k/n)$, so Jensen's inequality and $(2m-\nobreak1)!! \le m^m$ give
\[
 Z_\emptyset \ge \left(\frac{2\pi}{n}\right)^{k/2}e^{-F_k},
 \qquad F_k:=n\sum_{m=2}^M a_{2m}(2m-1)!!\left(\frac{k}{n}\right)^m .
\]
Put $\xi_{\mathrm G}=4k/(\pi^2 n)$. For $2\le m\le M$ and $\xi_{\mathrm G}M\le1/16$, the coefficient and Gaussian moment bounds give a summand at most $(\pi^2/8)\xi_{\mathrm G}^2 m^2 16^{-(m-2)}$, so the inner sum is $O(k^2/n^2)$ and $F_k = O(k^2/n)$. Meanwhile, for $|x| \le \pi/4$ ($\cos^2 x \ge 1/2$) and all $y \in \R$,
\[
 |\cos(x-iy)|^2 = \cos^2 x + \frac{\cosh(2y)-1}{2} \le \cos^2 x\cosh(2y) \le e^{2y^2}\cos^2 x,
\]
so $\int_{\mathcal G_A} |\prod_{j=1}^n \cos(c_j\cdot\nobreak\phi -\nobreak iv_j)|\, d\phi \le e^{\|v\|_2^2} Z_\emptyset$.

\proofstep{Step 3 (Large phases cost little inside the ball)}
For $\phi \in \mathcal{B}(0,r_k)\setminus\mathcal G_A$ and $\|v\|_\infty \le 1$, set $S = S(\phi) := \{j \in\nobreak [n] : |c_j\cdot\nobreak\phi| \ge\nobreak \pi/4\}$. Since $\sum_{j=1}^n (c_j\cdot\nobreak\phi)^2 = n\|\phi\|_2^2 \le (C_0')^2 k$, we have $1 \le s = |S| \le \lfloor K_1' k \rfloor \le S_{\max}$. Using $|\cos(x-\nobreak iy)| \le \cosh y \le e^{y^2}$ for $j \in S$ and $|\cos(x-\nobreak iy)| \le e^{y^2}\cos x \le e^{y^2 - P_M(x)}$ for $j \notin S$, the integral over $\mathcal{B}(0,r_k)\setminus\mathcal G_A$ is at most
\[
 e^{\|v\|_2^2}\sum_{s=1}^{\lfloor K_1' k \rfloor} \sum_{|S|=s} Z_S \mu_S^{(M)}(E_S), \qquad E_S := \bigl\{\phi : |c_j\cdot\phi| \ge \pi/4\ \forall j \in S\bigr\}.
\]
Since $V_S^{(M)}$ is even and $\Sigma_S\preceq (2/n)I_k$, the phase $c_j\cdot\phi$ is symmetric under $\mu_S^{(M)}$ and $\sqrt{2k/n}$-Lipschitz in $\tilde\phi$, so Herbst gives $\PP(|c_j\cdot\nobreak\phi| >\nobreak u) \le 2 e^{-n u^2/(4k)}$ for $u\ge0$, and $\E[(c_j\cdot\nobreak\phi)^{2m}] \le 2 m! (4k/n)^m$. In $\E_{\mu_S^{(M)}}[P_M(c_j\cdot\nobreak\phi)]$, the $m=1$ term is $O(k/n)$. Put $\xi_{\mathrm H}=16k/(\pi^2 n)$. Using $m!\le m^m$, each higher term is at most $(\pi^2/4)\xi_{\mathrm H}^2m^2 16^{-(m-2)}$ when $\xi_{\mathrm H}M\le1/16$. The expectation is therefore $O(k/n)$. Jensen's inequality applied to $Z_\emptyset / Z_S = \E_{\mu_S^{(M)}}[\exp(-\nobreak\sum_{j\in S} P_M(c_j\cdot\nobreak\phi))]$ yields $Z_S / Z_\emptyset \le e^{O(ks/n)}$.

Meanwhile on $E_S$, $g(\tilde\phi) := \|A_{:,S}^{\mathsf T}\phi\|_2 \ge (\pi/4)\sqrt{s}$, whereas the phases have mean zero and Poincar\'e bounds the sum of their variances, $\E[g^2]=\sum_{j\in S}\operatorname{Var}(c_j\cdot\phi) \le 2ks/n \implies \E[g] \le 0.1\sqrt{s}$ (for $c_*$ small). Since $g$ is $\|A_{:,S}^{\mathsf T}\Sigma_S^{1/2}\|_{\mathrm{op}} \le \sqrt{2/n}\|A_{:,S}\|_{\mathrm{op}}$-Lipschitz in $\tilde\phi$, Herbst and (I1) give
\[
 \mu_S^{(M)}(E_S) \le \exp\!\left(-\frac{(\pi/4 - 0.1)^2 s n}{4\|A_{:,S}\|_{\mathrm{op}}^2}\right) \le \exp\!\left(-\frac{c_8 s n}{\max(t, 10) + s\log(en/s)}\right)
\]
for $c_8 := (\pi/4 -\nobreak 0.1)^2/(4C_6)$. The binomial factor and partition ratio contribute at most $s\log(en/s)+O(ks/n)$ to the logarithm of the bound. We compare this contribution with the negative exponent in two cases.
\begin{itemize}
\item If $s\log(en/s)\le\max(t,10)$, the negative exponent is at most $-c_8 sn/(2\max(t,10))$. Take $c_*$ small and $n_1$ large so that this is at most $-6s\log n$. The binomial factor and partition ratio contribute at most $2s\log n$ for large $n$. The total is at most $-4s\log n$.
\item If $s\log(en/s) > \max(t, 10)$, then $s \le K_1' c_* n/\log n < n/e$ and monotonicity of $s \mapsto s(\log(en/s))^2$ on $[1, n/e]$ yield $s(\log(en/s))^2 = O(n(\log\log n)^2/\log n) \le (c_8/8)n$ for $n \ge n_1$, so $s\log(en/s)\le c_8n/(8\log(en/s))$. The term $O(ks/n)$ from the partition ratio is at most $s\log(en/s)$ for large $n$. Together they absorb at most half the negative term $-c_8n/(2\log(en/s))$, leaving at most $-c_8n/(4\log(en))$.
\end{itemize}
Since the first case sums to at most $n^{-4}/(1-\nobreak n^{-4})$ and the second has at most $n$ terms of size at most $\exp(-\nobreak c_8 n/(4\log(en)))$, their sum is at most $1/100$ for $n\ge n_1$, so the inner integral is at most $e^{\|v\|_2^2}Z_\emptyset/100$.

\proofstep{Step 4 (The outer integral is small)}
On $\mathcal F_k\setminus \mathcal{B}(0,r_k)$ with $\|v\|_\infty \le 1$, $\sinh^2 y \le 1.4 y^2$ gives $|\cos(x-\nobreak iy)|^2 \le \exp(-\nobreak\sin^2 x +\nobreak 1.4 y^2)$. Using (I2) and $|\mathcal F_k| = 2(\pi/2)^k$, the outer integral is at most
\begin{multline*}
 e^{0.7\|v\|_2^2}\!\left[\left(\frac{2\pi}{\kappa n}\right)^{k/2}\PP(\chi_k^2 \ge 90 k) + 2\left(\frac{\pi}{2}\right)^k e^{-\kappa n/2}\right] \\*
 \le e^{\|v\|_2^2}\!\left(e^{-38 k}\left(\frac{2\pi}{n}\right)^{k/2} + 2\left(\frac{\pi}{2}\right)^k e^{-0.0005 n}\right) \le \frac{1}{100} e^{\|v\|_2^2} Z_\emptyset.
\end{multline*}
For the last inequality, write $Z_\emptyset\ge (2\pi/n)^{k/2}e^{-Ck^2/n}$ with $C$ absolute and choose $c_*$ so that $Ck^2/n\le k$. Dividing the bracket in the second line by $Z_\emptyset$ then leaves its first term at most $e^{-37k}$ and its second at most $2\exp(-\nobreak0.0005n+\nobreak k+\nobreak(k/2)\log(\pi n/8))$, which for sufficiently small $c_*$ is at most $2e^{-0.00025n}$ since $k\le c_*n/\log n$, so the two bounds sum to at most $1/100$ for sufficiently large $n$. Setting $v = 0$ yields
\[
 2^{-n}\operatorname{ext}(A) \ge \frac{6}{25}\left(\frac{2}{\pi}\right)^k Z_\emptyset
 \ge \frac{6}{25}\left(\frac{8}{\pi n}\right)^{k/2} e^{-F_k}.
\]
Choose $C_{\mathrm{ext}}\ge1/2$ greater than the uniform constant in $F_k=O(k^2/n)$. This gives (1) with the same $L_k$ for every good prefix of height $k$ in the stated range. For $\|v\|_\infty \le 1$, summing the major, inner, and outer upper estimates bounds $2^{-n}\sum_{Ax=0} e^{x\cdot v}$ by $(51/100)(2/\pi)^k e^{\|v\|_2^2} Z_\emptyset$; dividing by the untilted lower bound gives $\E[e^{x\cdot v}] \le (17/8) e^{\|v\|_2^2} \le 3e^{\|v\|_2^2}$. For $u>0$, splitting any $w\in \mathbb S^{n-1}$ at $|w_j|>4/u$ gives $|x\cdot w_{\mathrm{big}}| \le u/4$ deterministically and $v = (u/4)w_{\mathrm{small}}$ with $\|v\|_\infty \le 1$, $\|v\|_2^2 \le u^2/16$; Markov's inequality on $\cosh(x\cdot\nobreak v)$ yields
\[
 \PP(|x\cdot w| > u) \le 6 e^{-u^2/8}.
\]
Extending $v'$ by zeros outside $S$ and integrating this tail bounds the squared exponential moment by $1+6\beta/(1/8-\nobreak\beta)=35/23<2.2$. This proves (2).
\end{proof}

The linear moment bound extends to all $v\in\R^n$ with the same constant $17/8$: setting the coordinates with $|v_j|>1$ to zero defines $v_0$, and at each such coordinate $x_jv_j\le |v_j|\le v_j^2$, so $e^{x\cdot v}\le e^{x\cdot v_0}\exp(\|v\|_2^2-\|v_0\|_2^2)$ pointwise.

On matrices satisfying both (I1)--(I2) and Lin's far-field test~\cite[\mbox{Definition~6.7}]{Lin2026}, for $k<t$ and $n\ge20000\,t^2\log(2\pi n)$ his estimate~\cite[\mbox{Proposition~7.1}]{Lin2026} exceeds the lower bound with $e^{-F_k}$ in Step~4 of Lemma~\ref{lem:good-extension-count} for all sufficiently large $n$. In the same units as (1), the prefactor is $(1-\delta_k)/2>1/4$, since the error $\delta_k$ there tends to zero uniformly in this range. His exponential loss is $e^{-k^2/(4n)}$. The $m=2$ term in $F_k$ is $k^2/(4n)$ and the remaining terms are nonnegative. The gain of (1) is that it applies up to target height $c_*n/\log n$.

\begin{lemma}[The process stays good with probability at least $1/2$]
\label{lem:stopped-process-survival}
Let $n \ge n_1$ be divisible by four and let $1 \le t \le c_* n / \log n$ be an integer, with $c_* > 0$ sufficiently small and $n_1$ sufficiently large (both absolute constants). Start from $A^{(1)} = (1_n^{\mathsf T})$ and, while the current prefix $A^{(k)}$ is good and $k<t$, sample $x^{(k+1)} \sim \mathrm{Unif}(\{\pm\nobreak 1\}^n \cap\nobreak \ker A^{(k)})$. Let $\tau$ be the first visited height at which goodness fails, or $t+1$ if it never fails. After such a failure freeze the matrix at $A^{(\tau)}$. Then $\PP(\tau \le\nobreak t) \le 1/2$.
\end{lemma}

\begin{proof}
At a good prefix, Lemma~\ref{lem:good-extension-count}(1) gives at least one extension, so the sampling rule is defined. The initial row $A^{(1)} = (1_n^{\mathsf T})$ is good for every target height $t$, since $\mathcal E(A^{(1)}) = 1$ and $\Psi_1(\phi) = n\sin^2\phi \ge (4/\pi^2)n\phi^2 \ge \kappa n\phi^2$ on $\mathcal F_1 = [-\nobreak\pi/2, \pi/2]$. Thus $\PP(\tau \le\nobreak 1) = 0$, and it remains to consider $t \ge 2$.

\proofstep{Step 1 (A supermartingale bounds failures of (I1))}
Let $E_1$ be the event that (I1) fails at the stopping prefix, including when (I2) also fails there. Let $\mathcal J_k$ be the $\sigma$-algebra generated by the history through height $\min(k,\tau)$. On $\{\tau>k\}$ with $k<t$, the squared moment bound of Lemma~\ref{lem:good-extension-count}(2), applied to each net summand, gives
\[
 \E[\mathcal E(A^{(k+1)})\mid\mathcal J_k]\le e^{C_4\beta}\mathcal E(A^{(k)}).
\]
For $k=1$ the net weights sum to at most one, which equals the assigned value of $\mathcal E(A^{(1)})$. Since the matrix stays fixed from the first failure onwards, $M_k:=e^{-C_4\beta k}\mathcal E(A^{(\min(k,\tau))})$ is a nonnegative supermartingale with $M_1\le1$. On $E_1$, the failed threshold at $\tau$ and $t\le\max(t,10)$ give $M_t>e^{\max(t,10)}$, so Markov's inequality yields $\PP(E_1)\le e^{-\max(t,10)}$.

\proofstep{Step 2 (Condition (I1) controls the inner ball)}
Fix a height $2\le k\le t$ for Steps~2 and~3.
At a visited prefix $A^{(k)}$ satisfying (I1), take any $\theta$ with $\|\theta\|_2\le r_{\log,k}=C_0\sqrt{k\log n/n}$. Write $S:=\{j\in[n]:|c_j\cdot\theta|\ge\pi/4\}$. Since $A^{(k)}(A^{(k)})^{\mathsf T}=nI_k$, the sum of all squared phases is $n\|\theta\|_2^2\le C_0^2k\log n$. Thus $|S|\le\lfloor(16/\pi^2)C_0^2 k\log n\rfloor\le S_{\max}$, and (I1) gives $\sum_{j\in S}(c_j\cdot\nobreak\theta)^2 \le (1/2)n\|\theta\|_2^2$ (vacuously if $S = \emptyset$), hence $\sum_{j\notin S}(c_j\cdot\nobreak\theta)^2 \ge (1/2)n\|\theta\|_2^2$ and, since $\sin^2 x \ge (8/\pi^2)x^2$ for $|x| \le \pi/4$, $\Psi_k(\theta) \ge (4/\pi^2)n\|\theta\|_2^2 \ge \kappa n\|\theta\|_2^2$ deterministically.

\proofstep{Step 3 (The recursion controls the outer nets)}
Fix $\theta$ in the Voronoi cell outside the closed ball of radius $r_{\log,k}$. Voronoi minimality against $\pm\pi e_a \in \Lambda_k$ and $(\pi/2)(\pm\nobreak e_a \pm\nobreak e_b) \in \Lambda_k$ ($a \ne b$) forces $|\theta_a| \le \pi/2$ and $|\theta_a| + |\theta_b| \le \pi/2$, so at most one coordinate $m^*$ has $|\theta_{m^*}| > \pi/4$. If such an index $m^*$ exists, is at least two, and has $|\theta_{m^*}| > \pi/2 - 1/8$, set $\theta' := \theta - (\pi/2)e_1 - (\pi/2)\operatorname{sgn}(\theta_{m^*})e_{m^*}$. In every other case set $\theta' := \theta$. Since $x^{(1)} = 1_n$ gives $c_{1,j} = 1$, $c_j\cdot(\theta -\nobreak \theta') \in \{0, \pi\}$ preserves $\Psi_k(\theta') = \Psi_k(\theta)$ identically, while $|\theta'_m| \le \pi/2 - 1/8$ for all $m \ge 2$ (and if $|\theta'_m| \le 1/8$ for all $m \ge 1$, then $\theta' = \theta$). On $\{\tau\ge m\}$, row $m$ has been visited. Put
\[
 Y_j^{(m)}:=\sum_{a=1}^m x_j^{(a)}\theta'_a,\qquad
 Y_m^\Sigma:=\sum_{j=1}^n\sin^2(Y_j^{(m)}).
\]
Let $f_m:=\E[Z_m]$, with $\alpha_0=1/100$ and
\[
 Z_m:=\begin{cases}
 e^{-\alpha_0 Y_m^\Sigma},&\tau\ge m,\\
 0,&\tau<m.
 \end{cases}
\]
Let $1\le m<k$. The event $\{\tau\ge m+1\}=\{\tau>m\}$ belongs to $\mathcal J_m$ and selects good prefixes. On that event, expanding ${\sin^2(Y_j^{(m)} + x_j^{(m+1)}\theta'_{m+1})}$ gives
\[
 Y_{m+1}^\Sigma = \cos(2\theta'_{m+1}) Y_m^\Sigma + n\sin^2\theta'_{m+1} - \frac{1}{\alpha_0} x^{(m+1)} \cdot v, \qquad v_j := -\frac{\alpha_0}{2}\sin(2\theta'_{m+1})\sin(2Y_j^{(m)}),
\]
where $\|v\|_\infty \le \alpha_0/2 < 1$ and $\|v\|_2^2 \le \min\bigl(4\alpha_0^2(\theta'_{m+1})^2 Y_m^\Sigma, (\alpha_0^2/4)n\bigr)$. In $\E[Z_{m+1}\mid\mathcal J_m]$ the contribution off $\{\tau>m\}$ is zero. On $\{\tau>m\}$, Lemma~\ref{lem:good-extension-count}(2) bounds the conditional moment of $e^{x^{(m+1)}\cdot v}$ by $3e^{\|v\|_2^2}$. The bound for the small angle uses $\E[Z_m\,;\,\tau>m]\le f_m$. We split into two cases according to the size of $|\theta'_{m+1}|$.
\begin{itemize}
\item If $|\theta'_{m+1}| \le 1/8$, then for $Y_m^\Sigma \le n/4$ this term is $Y_m^\Sigma+\allowbreak(n-\nobreak 2Y_m^\Sigma)\sin^2\theta'_{m+1}$, which is at least $Y_m^\Sigma+0.497n(\theta'_{m+1})^2$ by $|\sin z|\ge |z|(1-z^2/6)$ for $|z|\le1/8$ and $\|v\|_2^2 \le \alpha_0^2 n(\theta'_{m+1})^2$, while on $Y_m^\Sigma > n/4$ we have $\cos(2\theta'_{m+1})Y_m^\Sigma > 0.242 n$ and $\|v\|_2^2 \le (\alpha_0^2/16)n$, yielding
\[
 f_{m+1} \le 3 e^{-0.004 n(\theta'_{m+1})^2} f_m + 3 e^{-0.0024 n}.
\]
\item If $1/8 < |\theta'_{m+1}| \le \pi/2 - 1/8$, affinity in $Y_m^\Sigma\in[0,n]$ gives $\cos(2\theta'_{m+1})Y_m^\Sigma + n\sin^2\theta'_{m+1} \ge n\min(\sin^2\theta'_{m+1}, \cos^2\theta'_{m+1}) \ge n\sin^2(1/8) > 0.01554 n$ and $\|v\|_2^2 \le (\alpha_0^2/4)n$, yielding
\[
 f_{m+1} \le 3 e^{-0.00013 n}.
\]
\end{itemize}
At $m = 1$, $f_1 = e^{-\alpha_0 n\sin^2\theta'_1}$ obeys $f_1 \le e^{-0.004 n(\theta'_1)^2}$ for $|\theta'_1| \le 1/8$ and $f_1 \le e^{-0.00013 n}$ for $1/8 < |\theta'_1| \le \pi/2 + 1/8$. If all coordinates have $|\theta'_m|\le1/8$, then $\theta'=\theta$, and the product of the small-coordinate factors bounds the propagated $f_1$ term by $3^{k-1}e^{-0.004n\|\theta\|_2^2}$. Otherwise the last large coordinate, at index $m_1$, gives $f_{m_1}\le3e^{-0.00013n}$, and the later multipliers are at most $3$. In each case at most $k-1$ subsequent additive errors contribute, each at most $3^k e^{-0.0024n}$. Hence
\[
 f_k \le (k+1)3^k \exp\bigl(-0.00013 n\min(\|\theta\|_2^2, 1)\bigr),
\]
whence
\[
 \PP\bigl(\Psi_k(\theta) < 6\kappa n\min(\|\theta\|_2^2, 1),\, \tau > k-1\bigr) \le (k+1)3^k \exp\bigl(-0.00007 n\min(\|\theta\|_2^2, 1)\bigr).
\]
The gradient $\nabla\Psi_k(\theta)$ is $A^{(k)}(\sin(2c_j\cdot\theta))_{j=1}^n$. Its norm is at most $n$, since $A^{(k)}(A^{(k)})^{\mathsf T}=nI_k$ and the sine vector has norm at most $\sqrt n$. We cover $\mathcal F_k \setminus \mathcal{B}(0,r_{\log,k})$ ($r_{\log, k} \le C_0\sqrt{c_*} < 1$) with maximal separated nets centred in this region.
\begin{itemize}
\item For each dyadic radius $r = 2^{-j} \ge r_{\log, k}/2$ ($j \ge 1$), let $\mathcal N_r$ be a maximal $\varepsilon(r)$-separated subset of $\{\theta \in\nobreak \mathcal F_k : r\le\nobreak\|\theta\|_2\le\nobreak2r,\ \|\theta\|_2>\nobreak r_{\log,k}\}$ with $\varepsilon(r) = \kappa r^2/2$. Disjoint $\varepsilon(r)/2$-balls inside $\mathcal{B}(0,2r+\nobreak\varepsilon(r)/2)$ give
\[
 |\mathcal N_r| \le \left(\frac{9}{\kappa r}\right)^k \le e^{k\log n}.
\]
\item Let $\mathcal N_{\mathrm{out}}$ be a maximal $\kappa$-separated subset of $\mathcal F_k \setminus \mathcal{B}(0,1)$. The centres lie in the cube $[-\nobreak\pi/2,\pi/2]^k$, so their Euclidean norms are at most $(\pi/2)\sqrt{k}$. The disjoint open $\kappa/2$-balls about them lie in $\mathcal{B}(0,(\pi/2)\sqrt{k}+\kappa/2)$. The volume ratio gives
\[
 |\mathcal N_{\mathrm{out}}| \le \left(\frac{\pi\sqrt{k} + \kappa}{\kappa}\right)^k \le \bigl(4000\sqrt{k}\bigr)^k \le e^{2k\log n}.
\]
\end{itemize}
Every net centre $\theta_0$ lies in $\mathcal F_k$ with $\|\theta_0\|_2>r_{\log,k}$ (Step~2 covers equality), so the pointwise bound applies to $\theta_0$ with failure probability at most $(k+\nobreak1)3^k e^{-100 k\log n}$ at $C_0=1200$, because $0.00007 C_0^2>100$ and $r_{\log,k}<1$. For a centre beyond the unit ball, the same exponent bound follows from $100k\log n\le 100c_* n\le 0.00007n$. If $\Psi_k(\theta_0) \ge 6\kappa n\min(\|\theta_0\|_2^2, 1)$ at the nearest net centre $\theta_0$, then $|\Psi_k(\theta) - \Psi_k(\theta_0)| \le n\|\theta - \theta_0\|_2$ gives $\Psi_k(\theta) \ge {6\kappa nr^2 - \kappa nr^2/2} \ge \kappa n\|\theta\|_2^2$ on a dyadic shell ($\|\theta\|_2 \le 2r$) and $\Psi_k(\theta) \ge 5\kappa n$ on the outer region, so (I2) holds on $\mathcal F_k \setminus \mathcal{B}(0,r_{\log,k})$ whenever no net centre fails. If goodness first fails at height $k$ while (I1) still holds there, the process has $\tau>k-1$ and at least one net centre fails; the union bound for these joint events over all centres and heights is
\[
 \sum_{k=2}^t \bigl(O(\log n)n^k+n^{2k}\bigr)(k+1)3^k n^{-100k}=o(1),
\]
uniformly in $t$, by extending the geometric sum over all $k\ge2$. Thus the failure probability is at most $e^{-\max(t,10)}$ plus this sum. For sufficiently large $n$ the sum is at most $1/4$, so $\PP(\tau\le t)\le e^{-\max(t,10)}+1/4<1/2$.
\end{proof}

\begin{theorem}[Counting $t \times n$ partial Hadamard matrices]
\label{thm:partial-hadamard-count}
Let $1 \le t \le n$ be integers.
\begin{enumerate}
\item \emph{(Known~\cite[\mbox{p.~245}]{Hadamard1893}.)} $H(2,n) = 0$ if $2 \nmid n$, and $H(t,n) = 0$ for all $t \ge 3$ if $4 \nmid n$.
\item There exist absolute constants $0 < c_* < 2\log 2$ and $C_* > 0$ such that for every $n$ with $4 \mid n$ and every $1 \le t \le c_* n / \log n$,
\[
 H(t, n) \ge 2^{tn - \frac{t(t-1)}{4}\log_2(\frac{\pi n}{8}) - C_*(t + \frac{t^3}{n})}.
\]
Let $H_{\mathrm{eq}}(t, n)$ count the orbits of $\mathcal H(t,n)$ under left and right multiplication by signed permutation matrices, with action group $(\{\pm\nobreak 1\}^t \rtimes S_t) \times (\{\pm\nobreak 1\}^n \rtimes S_n)$. In particular, whenever $4 \mid n$ and $t = o(n/\log n)$ (for instance $t \le n^{1-\delta}$ for a fixed $\delta > 0$), $H(t, n) = 2^{(1-o(1))tn}$; if additionally $t = \omega(\log n)$, then $H_{\mathrm{eq}}(t, n) = 2^{(1-o(1))tn}$. Moreover, for $4\mid n$ and $1\le t\le c n/\log n$ ($0 < c \le c_*$), $\frac{\log_2 H(t, n)}{tn} \ge 1 - \frac{c}{4\log 2} - o(1) > 0$, so $\log H(\lfloor c n/\log n\rfloor, n) \ge \frac{c\log 2}{8}\cdot\frac{n^2}{\log n}$ for every $n$ with $4 \mid n$ that is large enough in terms of $c$.
\item For all $1 \le t \le n$, $\log\max(1, H(t, n)) \le C' n^2/\log(3n)$ for an absolute constant $C' > 0$, so $H(t, n) \le 2^{o(tn)}$ whenever $t = \omega(n/\log n)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) is Hadamard's argument~\cite[\mbox{p.~245}]{Hadamard1893}, which he gives for square matrices and which uses only the first three rows. Multiplying each column $j$ of $A \in \mathcal H(t, n)$ by $A_{1j}$ preserves row orthogonality and makes the first row $1_n$: for $t \ge 2$ the second row then has $n/2$ entries of each sign, so $2 \mid n$, and for $t \ge 3$ the third row sums to zero over the $n/2$ columns where the second row is $+1$, so $n/2$ is even and $4 \mid n$. For Part~(2), $t = 1$ gives $H(1,n) = 2^n$ trivially, and for $t \ge 2$ the constraint $t \le c_* n / \log n$ with sufficiently small $c_*$ forces $n \ge n_1$. In the stopped process of Lemma~\ref{lem:stopped-process-survival}, with its prescribed start $x^{(1)}=1_n$, the probability of reaching a given surviving matrix $A^{(t)}$ is $\prod_{k=1}^{t-1} \operatorname{ext}(A^{(k)})^{-1} \le \prod_{k=1}^{t-1} L_k^{-1}$ by Lemma~\ref{lem:good-extension-count}(1). Since $\PP(\tau >\nobreak t) \ge 1/2$ by Lemma~\ref{lem:stopped-process-survival}, there are at least $(1/2)\prod_{k=1}^{t-1} L_k$ surviving matrices $A^{(t)}$ with $x^{(1)} = 1_n$; each has $2^n$ distinct images under column sign changes, and these sets of images are disjoint because every column-sign orbit has just one representative with first row $1_n$. Multiplying the extension bounds gives the factor $(8/(\pi n))^{t(t-1)/4}$ since $\sum_{k<t} k/2=t(t-\nobreak1)/4$. The base-two constant losses sum to $O(t)$, and the correction exponents sum to $O(t^3/n)$ since $\sum_{k<t}k^2=O(t^3)$. This yields the claimed lower bound on $H(t,n)$. Lemmas~\ref{lem:good-extension-count} and~\ref{lem:stopped-process-survival} stay true when $c_*$ decreases, so we may take $c_* < 2\log 2$.

The labelled counts in Part~(2) follow from this lower bound and $H(t,n)\le2^{tn}$. For classes we also use the orbit-size bound below. Assume $4\mid n$, $0<c\le c_*$ and $1\le t\le cn/\log n$. Since $\log_2(\pi n/8) < \log_2 n = \log n/\log 2$ and $t - 1 < cn/\log n$, the lower bound gives
\[
 \frac{\log_2 H(t, n)}{tn} \ge 1 - \frac{t - 1}{4n}\log_2\frac{\pi n}{8} - C_*\Bigl(\frac{1}{n} + \frac{t^2}{n^2}\Bigr) \ge 1 - \frac{c}{4\log 2} - C_*\Bigl(\frac{1}{n} + \frac{c^2}{(\log n)^2}\Bigr),
\]
whose last term tends to $0$ uniformly in $t$; the main term $1 - c/(4\log 2)$ exceeds $1/2$ because $c < 2\log 2$. If $t = o(n/\log n)$, which holds in particular when $t \le n^{1-\delta}$ for a fixed $\delta > 0$, then every $c > 0$ eventually has $t \le cn/\log n$, so $\log_2 H(t, n)/(tn) \to 1$. At $t=\lfloor cn/\log n\rfloor$, we have $t\sim cn/\log n$, so the same inequality gives the stronger asymptotic estimate
\[
 \log H(t,n)\ge\bigl(c\log 2-c^2/4-o(1)\bigr)\frac{n^2}{\log n}.
\]
In particular, the weaker coefficient $c\log 2/8$ in (2) holds for all sufficiently large $n$. For $H_{\mathrm{eq}}(t, n)$, each class has at most as many elements as the monomial group $(\{\pm\nobreak 1\}^t \rtimes S_t) \times (\{\pm\nobreak 1\}^n \rtimes S_n)$, whose order $2^{t+n} t!\, n! \le 2^{2n\log_2 n + O(n)}$ is $2^{o(tn)}$ whenever $t = \omega(\log n)$; so $H(t, n)2^{-o(tn)} \le H_{\mathrm{eq}}(t, n) \le H(t, n)$.

Part~(3) is Theorem~\ref{thm:hadamard-multiscale-count} with $G = nI_t$ and $K = 1$, because $\mathcal H(t, n) \subseteq \mathcal A(nI_t; t, n)$; it gives $C' := C_2(1)$. This is $o(tn)$ whenever $t\log n/n\to\infty$.
\end{proof}

For nonempty families, choosing the rows in order inside successive orthogonal complements gives the prefix bound $H(t,n) \le 2^{tn - t(t-1)/2} \le 2^{tn}$ (strictly smaller than $2^{tn}$ for $t \ge 2$). Part~(3) of Theorem~\ref{thm:partial-hadamard-count} improves on both bounds in order whenever $t/(n/\log n) \to \infty$.

\begin{remark}[Literature asymptotics in the smaller-height regime]
\label{rem:partial-hadamard-literature}
Assume $4\mid n$, and set $A_{t,n} := 2^{tn-(t-1)}(8/(\pi n))^{t(t-1)/4}$. For $t\ge2$, Lin~\cite[\mbox{Theorem~2.2}]{Lin2026} gives the uniform asymptotic
\[
 H(t,n)\sim B_{t,n}:=A_{t,n}\exp\!\left(-\frac{t(t-1)(2t-1)}{24n}\right)
 \qquad\text{if }\quad\frac{n}{t^2\log(2\pi n)}\longrightarrow\infty.
\]
Lin's explicit estimate~\cite[\mbox{Theorem~2.1 and Lemmas~8.1--8.2}]{Lin2026} gives
\[
 H(t,n)\ge\frac12A_{t,n}\exp\!\left(-\frac{t(t-1)(2t-1)}{24n}\right)
 \qquad\text{if }t\ge2\text{ and }n\ge10^5t^2\log(2\pi n).
\]
Taking base-two logarithms shows that the loss from the Gaussian term $tn-\frac{t(t-1)}{4}\log_2(\pi n/8)$ is at most $t+t(t-1)(2t-1)/(24n\log 2)<t+t^3/n$. Thus when $4\mid n$, $t\ge2$ and $n\ge10^5t^2\log(2\pi n)$, Lin's estimate gives the inequality of Theorem~\ref{thm:partial-hadamard-count}(2) with $C_*=1$. That theorem gives a lower bound with loss $O(t+t^3/n)$ in the exponent up to height $c_*n/\log n$.

As $n/t^3\to\infty$, Davis proves $H(t,n)\sim A_{t,n}$ uniformly for $t\ge2$~\cite[\mbox{Corollary~4.1}]{Davis2026}. Write $n=4s$ for his quarter-width $s$ and call his threshold constant $C_{\mathrm{D},0}$. Then $s\ge C_{\mathrm{D},0}t^3$ becomes $n\ge4C_{\mathrm{D},0}t^3$. For sufficiently large $t$ and $n\ge C_{\mathrm D}t^3$ with $C_{\mathrm D}=4C_{\mathrm{D},0}$, Davis~\cite[\mbox{Theorem~1.1}]{Davis2026} gives
\[
 \frac{H(t,n)}{A_{t,n}} = 1 - \frac{\binom{t}{3}}{2n} + O\!\left(\frac{t^2}{n} + \frac{t^{5/2}}{n^{3/2}} + \frac{t^6}{n^2} + e^{-c_{\mathrm D}t^2}\right),
\]
where $c_{\mathrm D}>0$ and the implied constant is absolute. Lin's and Davis's papers are preprints; further comparisons appear in Section~\ref{subsec:partial-comparisons}.
\end{remark}

\subsection{Counting at smaller heights}
\label{subsec:partial-comparisons}

The following comparisons use $4\mid n$ and the notation $A_{t,n}, B_{t,n}, C_{\mathrm D}, c_{\mathrm D}$ of Remark~\ref{rem:partial-hadamard-literature}. De Launey and Levin~\cite[\mbox{limits (55)--(56)}]{deLauneyLevin2010} proved $H(t,n)\sim A_{t,n}$ for every fixed $t\ge2$, and their Theorem~1 gives existence for $n\ge t^{12+\varepsilon}$ for each fixed $\varepsilon>0$ and sufficiently large $t$~\cite[\mbox{p.~3}]{deLauneyLevin2010}.
Montgomery~\cite[\mbox{Theorem~2}]{Montgomery2018} gives the same asymptotic for $3\le t<(1/6-\varepsilon)\log_2 n$ with fixed $\varepsilon>0$, by specializing his count of difference matrices over cyclic groups to the group of order two. Davis~\cite[\mbox{\S1}]{Davis2026} reports Canfield's unpublished extension to $n/t^4\to\infty$.

As $t\to\infty$ with $n/t^3\to C$ for fixed $C>0$, Lin's asymptotic~\cite[\mbox{Theorem~2.2 and \S1}]{Lin2026} gives $H(t,n)/A_{t,n}\to e^{-1/(12C)}$. As $C\to\infty$, this limit is $1-1/(12C)+O(C^{-2})$. Davis's expansion applies at sufficiently large $C>C_{\mathrm D}$, where its leading correction tends to $-1/(12C)$ and its error has limit superior $O(C^{-2})$. When $n$ is of order $t^3$, the term $O(t^6/n^2)$ has the same order in $t$ as the cubic correction. As $t\to\infty$, the full remainder is smaller in order than the correction if $n/t^3\to\infty$ and $n e^{-c_{\mathrm D}t^2}/t^3\to0$. At larger widths the exponential term can exceed the correction.

For the same count, the preprint~\cite[\mbox{Theorem~8.3}]{Hexagon2612.00499v1} extends Lin's asymptotic as $n\to\infty$, uniformly
to $n\ge C t^2\log\log\log n$ and $4\mid n$, for a sufficiently large
absolute $C$. It gives
\[
 \log\frac{H(t,n)}{B_{t,n}}=-\frac{\binom{t}{4}}{2n^2}
   +O\!\left(\frac{t^{11/2}}{n^3}\right).
\]
The quartic term is zero for $t<4$. Along $4\mid n$, the Hexagon
preprint~\cite{Hexagon2612.00499v1} uses the stopped row process of
Lemma~\ref{lem:stopped-process-survival} and the extension estimates of
Lemma~\ref{lem:good-extension-count} in its Proposition~9.1, Theorem~9.2 and
Corollary~9.3. For $t\to\infty$ and $n\ge Ct^2$ it gives
\[
 H(t,n)\ge (1-o(1))B_{t,n}\exp\!\left(-\frac{\binom{t}{4}}{2n^2}\right).
\]
If $n/t^2\to\infty$, it gives $H(t,n)\ge (1-\nobreak o(1))B_{t,n}$. On the
growing-height overlap $n\ge Ct^2$, these lower bounds and Lin's estimate
(where it applies) are sharper than the bound of
Theorem~\ref{thm:partial-hadamard-count}(2), which extends to heights up to
$c_*n/\log n$.

Consider partial Hadamard matrices with first row all ones and distinct columns. For $t\ge3$, remove the first row. In the resulting orthogonal array, each row is a binary \emph{factor} and each column is a \emph{run}. The array has strength two because each ordered sign pair occurs $n/4$ times in each pair of rows. Conversely, ordering a set of distinct runs and adding an all-ones row gives $n!$ normalized matrices, each with $2^n$ labelled images under column sign changes. Write $u=\min(n,2^{t-1}-n)$. For asymptotic formulas for the number of unordered sets of distinct runs, see Canfield, Gao, Greenhill, McKay, and Robinson~\cite[\mbox{Theorem~1.2, Eq.~(1.1) and \S8}]{CanfieldEtAl2009} when $u/t^{21}\to\infty$, and Kuperberg, Lovett, and Peled~\cite[\mbox{Theorem~2.5, Eqs.~(12), (15) and \S3.2}]{KuperbergLovettPeled2017} when $u\ge C t^{16}(\log t)^6$ for a sufficiently large absolute $C$. As $t\to\infty$ in either range, $u\le n$ and $\log n\le(t-1)\log2$ imply $n/(t^2\log(2\pi n))\to\infty$.

\section{Listing the realizations of a Gram matrix}
\label{sec:listing}

The machine reads an integer array $I$ and writes to initially zero integer
memory $M$, both indexed by $\N$. It runs a finite list of instructions from
instruction $0$. Operands $y,z$ are integer constants, fixed input cells
$I[a]$, or fixed memory cells $M[a]$. For indirect access an address $e$ is a
constant plus the contents of up to two fixed memory cells. With $x$ a fixed
memory cell, the instructions are $x:=y$, $x:=y\circ z$ ($+,-,\times$,
Euclidean quotient or remainder), $x:=I[e]$, $x:=M[e]$, $M[e]:=y$, fixed jumps
(unconditional or comparing $y,z$ by $<,\le,=,\ne,\ge,>$), append $y$, end
the current record, and \textup{halt}. Both the current record and the list of saved records start empty,
and ending a record saves it to the list and clears it. The machine stops
without halting at an invalid instruction, a negative address, division by
zero, or \textup{halt} with a nonempty current record.

The bit width of an integer $u$ is the least nonnegative integer $w$
such that $|u|<2^w$. An instruction costs $(w+1)^2$ bit operations, where
$w$ is the maximum width of the integers it names, reads, computes or writes,
including the jump target and each completed address. The maximum is zero
for an instruction involving no integers. Partial sums in forming an address
are omitted from this maximum. Time sums costs up to and including
\textup{halt}. Space is the peak sum through halt of the widths plus one sign
bit for each counted input cell and each memory cell written so far.
The counted input holds $t,n$, the alphabet index $0,1,2$ in the order
below, $B$ (encoded by $-1$ for infinity), then $G$ in row order. The
remaining input is zero. Each matrix is output as an uncounted record in row
order.

Consider a random-access cost model charging for the bits of both the address
and the data for each cell access. The program is fixed, so instruction
fetch and dispatch have constant cost. There are only constantly many
accesses per instruction, and each partial address sum has at most two more
bits than $w$ since it adds at most three terms. Appending an integer to a
stream takes $O(w+1)$ bits with a self-delimiting encoding, and ending a
record costs a fixed separator. Schoolbook arithmetic on the operands
takes $O((w+1)^2)$ bit operations, so the tariff bounds the combined
access, arithmetic, and output cost up to a constant factor.

The listing program takes integers $t,n\ge0$, $G\in\Z^{t\times t}$, an alphabet $\mathcal D$ chosen from $\{-\nobreak1,1\}$, $\{-\nobreak1,0,1\}$, $\Z$, and an entry bound $B\in\Z_{\ge0}\cup\{\infty\}$. It first reads $G$ and sets $E$ to the least of $B$, $d_{\max}:=\max(\{0\}\cup\nobreak\{G_{ii}:1\le i\le t\})$, and (for a finite alphabet) $1$. Its first use of the encoded bound $B$ is a comparison with $d_{\max}$, and it reads the code again only when $B<d_{\max}$, so any later read fits within the Gram width (a finite bound $B$ occupies at most $\lceil\log_2(2+\nobreak B)\rceil$ magnitude bits and one sign bit, whereas the infinity code $-1$ has constant width). A negative diagonal forces the program to halt during setup, before any row scan or output, because a squared norm is nonnegative.

Otherwise the program attempts to select an ordered list $\mathcal I$ of $r$ pivot indices by Bareiss elimination, producing a \emph{pivot plan} consisting of $\mathcal I$, a denominator $\delta$, and a $t\times r$ numerator matrix $C_{\mathrm{num}}$. The certificate requires distinct indices, $r\le n$, $\delta>0$, and $\delta G=C_{\mathrm{num}}G[\mathcal I,\cdot\nobreak]$ (selecting the rows in $\mathcal I$ across all columns); if it passes, the search uses $G'=G[\mathcal I,\mathcal I]$ and height $h=r$, and otherwise $G'=G$ and $h=t$.

A prefix of height $j\le h$ passes if its Gram is the leading $j\times j$ block of $G'$ and its entries lie in $\mathcal D\cap\nobreak[-\nobreak E',E']$, where $E'=\min(E,\max(\{0\}\cup\{G'_{ii}:1\le i\le h\}))$. At a passing prefix with $j<h$, the scan reads $G'_{j+1,j+1}$ and assigns coordinates from last to first, trying values from $E'$ down to $-E'$ and pruning whenever the squared-norm remainder turns negative. Each full row reaching remainder zero is visited as a direct child: the program checks membership in $\mathcal D$ and the inner products with preceding rows against both symmetric entries of $G'$, recurses if the extended prefix passes, and returns to depth $j$ after finishing the recursive visit.

At a passing leaf ($j=h$), the full search emits the rows directly. In the pivot search, writing $A_{\mathcal I}$ for the $r$ searched rows, the program computes $C_{\mathrm{num}}A_{\mathcal I}/\delta$ in row order, rejecting at the first inexact quotient. When all quotients are exact, it verifies that the reconstructed pivot rows match $A_{\mathcal I}$, that the full Gram equals $G$, and that every entry lies in $\mathcal D\cap\nobreak[-\nobreak E,E]$ (imposing $B$, since $E\le B$ and every integer entry has magnitude at most its row's squared norm).

\begin{theorem}[Listing every realization]
\label{thm:listing}
There are a program for this machine and polynomials
$P_{\mathrm{time}},P_{\mathrm{space}}$ in three variables with nonnegative
integer coefficients.
The input has integers $t,n\ge0$, $G\in\Z^{t\times t}$, an alphabet $\mathcal D$
chosen from $\{-\nobreak1,1\}$, $\{-\nobreak1,0,1\}$, $\Z$, and an entry bound
$B\in\Z_{\ge0}\cup\{\infty\}$. For an integral $k\times k$ matrix $G_0$ write
$\mathcal S(G_0)$ for the matrices $A\in\mathcal D^{k\times n}$ with
$AA^{\mathsf T}=G_0$ and $|A_{ab}|\le B$ for every entry.
Let $b_G=\lceil\log_2(2+\nobreak\max_{i,j}|G_{ij}|)\rceil$, taking the empty
maximum as zero, and $b_B=\lceil\log_2(2+\nobreak B)\rceil$ for finite $B$ and
$0$ otherwise.
In (3) to (6) the time bound is
$F P_{\mathrm{time}}(t,n,b_G)+(b_B+\nobreak1)^2[B<\nobreak\infty]$ bit operations, where
$[B<\nobreak\infty]$ is $1$ for finite $B$ and $0$ otherwise.
\begin{enumerate}
\item The program halts and outputs each element of $\mathcal S(G)$ exactly
once, and nothing else.
\item Its space is at most $P_{\mathrm{space}}(t,n,b_G)+b_B$ bits.
\item For each $K\ge1$ there is $C_K$ with
$F=\exp(C_K n^2/\log(3+\nobreak n))$ if every $G_{ii}\le K^2 n$.
\item There is an absolute $C$ with $F=\exp(Cn^2/\log(3+\nobreak n))$
for either finite alphabet and every $G$.
\item For each $K\ge1$ there is $C'_K$ with
$F=\exp(C'_K n^2(\log\log(3+\nobreak n))^2/\log(3+\nobreak n))$ under $\tr G\le K^2n^2$.
\item For every input, $F=(2E+\nobreak1)^nN_G$. Here $E$ is the least of $B$,
$\max(\{0\}\cup\nobreak\{G_{ii}:1\le\nobreak i\le\nobreak t\})$ and, for a finite alphabet, $1$.
Here $N_G=\max_{G_0}|\mathcal S(G_0)|$, where $G_0$ uses the same ordered list
of distinct indices of $G$ on both axes, including the empty list.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
The complete proof is machine-checked in the Lean supplement (see Formal verification); we sketch the main steps. From its initial state the program halts on every input, entering no row scan when $G$ has a negative diagonal. On either search route, each passing prefix of $j<h$ rows enters a row scan exactly once before halt, and that scan visits every row $(a_1,\ldots,a_n)\in(\Z\cap\nobreak[-\nobreak E',E'])^n$ of squared norm $G'_{j+1,j+1}$ once as a direct child in decreasing lexicographic order from the last coordinate while preserving the parent prefix and all previously emitted records across recursive calls. Indeed, because a row of the target squared norm never exhausts its remaining norm early and reaches the prefix test if and only if its final remainder is zero, the descending coordinate trials visit all rows of that norm in decreasing lexicographic order. Setup halts on a negative diagonal without entering a scan; otherwise it initializes the empty prefix on the chosen route, starting a scan when $h>0$ and proceeding directly to a leaf when $h=0$. Induction on $h-j$ shows that each passing prefix of height $j<h$ enters a scan exactly once: failing children return immediately, passing leaves run the leaf step without scanning, and each passing non-leaf child runs its own scan recursively while restoring the parent's prefix on return. Since distinct children differ at row $j+1$, scan entries correspond bijectively to shorter passing prefixes, and the return at depth zero halts the machine.

If $G$ is positive semidefinite of rank at most $n$, the pivot plan passes the certificate with $r=\rank G$, $\delta=\det G'$, and Cramer numerators $C_{\mathrm{num}}=(c_{ia})$, where $c_{ia}$ is the determinant of $G'$ with column $a$ replaced by $(G_{ui})_{u\in\mathcal I}$, and every $t\times n$ integer realization $A$ satisfies $\delta A=C_{\mathrm{num}}A_{\mathcal I}$. Indeed, in Bareiss elimination the active diagonals are positive multiples of the current Schur-complement diagonals. Skipping zero diagonals (whose rows and columns stay zero) and pivoting on each positive entry selects $r=\rank G$ basis rows; for $r>0$, Cramer's rule gives $\delta=\det G'$ and Bareiss numerators $C_{\mathrm{num}}$ passing the certificate~\cite[\mbox{\S~I, Eqs.~(10), (13), and \S~II.B}]{Bareiss1966}, while $r=0$ gives $G=0$, $\delta=1$, and empty $C_{\mathrm{num}}$. Hence for positive semidefinite $G$ of rank at most $n$ the machine accepts the certified plan and enters the pivot search with the plan and $G'$ in memory. For any certified plan and integer realization $A$, each row of $\delta A-C_{\mathrm{num}}A_{\mathcal I}$ lies in the row span of $A$ and is orthogonal to it by the certificate, so $\delta A=C_{\mathrm{num}}A_{\mathcal I}$. Each $A\in\mathcal S(G)$ has passing pivot leaf $A_{\mathcal I}$, where exact division recovers $A$ and passes the leaf check, while that check accepts only leaves whose reconstruction lies in $\mathcal S(G)$ and matches the leaf on $\mathcal I$. Inputs that trigger an $(n+1)$st pivot or fail the certificate use the full search without reconstruction, and negative diagonals halt during setup; combining with the first paragraph gives~(1).

All intermediate integers during Bareiss elimination and certificate verification have polynomial bit width in $t$, $n$, and $b_G$. By the Leibniz expansion, every minor of $G$ of order $q \le t$ has magnitude at most $q!(2^{b_G})^q \le 2^{q(b_G+q)}$, bounding all stored minors, $\delta$, and $C_{\mathrm{num}}$; the divisions of Bareiss elimination and the partial inner products in the certificate check stay within bit width $O((t+n)(b_G+t))$. Since the elimination tables, pivot data, and active Gram occupy $O(t^2+n^2)$ cells and Bareiss elimination and certificate verification execute polynomially many operations in $t$ and $n$, those setup phases run in polynomial time and space in $t$, $n$, and $b_G$.

At any one depth there are at most $N_G$ passing prefixes, since each uses an ordered principal submatrix of $G$ and satisfies the original input conditions. Each passing prefix explores a coordinate tree of at most $\sum_{a=0}^{n}(2E'+1)^a\le(n+1)(2E+1)^n$ nodes (including trials rejected by the squared-norm test), across at most $h$ depths plus the initial prefix. Because each phase executes polynomially many instructions in $t$, $n$, and $b_G$ on operands of polynomial bit width (with only the initial comparison against a finite entry bound $B$ able to exceed the Gram width, since any subsequent access to $B$ occurs only when $B < d_{\max}$), summing the phase costs yields polynomial allowances $P_{\mathrm{time}}(t,n,b_G)$ and $P_{\mathrm{space}}(t,n,b_G)$ satisfying~(2) and~(6).

For~(3)--(5), it remains to bound $N_G$ after setup. For each realizable principal submatrix $G_0$, if $\rank G_0=0$ (including the empty submatrix) then $G_0=0$ and $|\mathcal S(G_0)|\le1$. Otherwise $1\le\rank G_0\le n$, and restricting to a row basis of size $\rank G_0$ is injective by the row-basis reduction of Section~\ref{subsec:single-scale}; the basis Gram has trace at most $\tr G$ and inherits any per-row cap. For either finite alphabet, every realizable basis Gram has diagonal at most $n$. For $n\ge2$, Theorem~\ref{thm:hadamard-multiscale-count} bounds $|\mathcal S(G_0)|$ in~(3)--(4) and Theorem~\ref{thm:integer-gram-subquadratic} in~(5), while the scan factor has logarithm $O_K(n\log(3+n))$ under the caps (and at most $n\log 3$ in~(4)), absorbed into the exponents. At $n=0$, $N_G=1$; at $n=1$, a positive scalar norm has at most two scalar realizations.
\end{proof}

The time estimate in~(4) also holds whenever the clipped bound satisfies $E\le1$, and after excluding negative diagonals the sum of the largest $\min(t,n)$ diagonal entries may replace $\tr G$ in~(5).

For a positive definite Gram prescribed for a square sign matrix, Brent, Orrick, Osborn, and Zimmermann~\cite[\mbox{\S~4.1, pp.~7--11}]{BrentEtAl2011} normalize the first row by column sign changes and give two backtracking searches that halt at a first solution. Version~1 backtracks row by row. Version~2 groups columns with identical prefixes and uses Gaussian elimination with column pivoting to split groups; traversing the full compressed tree gives one representative per signed-column-permutation class. Their Gram-pair search also prescribes the column Gram, with variants for finding a first solution, listing up to signed row and column permutations (their Hadamard equivalence, as transposition exchanges row and column Grams), and random branch traversal~\cite[\mbox{Definition~3, p.~4, and \S~4.2, pp.~11--12}]{BrentEtAl2011}. By contrast, Theorem~\ref{thm:listing} takes a single integral Gram matrix (possibly singular or rectangular) over all three alphabets, lists every labelled realization once, and proves worst-case time and space bounds.

For a direct scan of the clipped input alphabet, the candidate count is $d^{tn}$ when $d=|\mathcal D\cap\nobreak[-\nobreak E,E]|\ge2$. In~(3) (and with an absolute constant in~(4)), the time bound without the separate finite-bound charge has logarithm $O_K(n^2/\log(3+\nobreak n)+\log(2+\nobreak t)+\log(2+\nobreak b_G))$; its counting term is $o(tn\log d)$, the logarithm of $d^{tn}$, whenever $t\log d$ grows faster than $n/\log(3+\nobreak n)$; in~(5) the corresponding scale is $n(\log\log(3+\nobreak n))^2/\log(3+\nobreak n)$.

\section{The open question for Hadamard matrices}
\label{sec:open-question}

Starting from $H(1)=2$, iterating Stepaniants's factorial doubling bound $H(2m)\ge m!\,H(m)^2$~\cite[\nolinkurl{factorial_doubling}]{Stepaniants2026Lean} at powers of two gives
\[
 H(2^k)\ge 2^{2^k}\prod_{i=1}^k\bigl((2^{i-1})!\bigr)^{2^{k-i}}
 \qquad(k\ge0).
\]
For $a_k:=2^{-k}\log_2 H(2^k)$ and $k\ge1$, the inequality gives
$a_k-a_{k-1}\ge \log_2(m!)/(2m)$ with $m=2^{k-1}$. This is
$(k-1)/2-O(1)$ by Stirling's formula, so summing the increments yields
$a_k\ge k^2/4-O(k)$. In terms of the order $n=2^k$, this says
\[
 \log_2 H(n)\ge \bigl(\tfrac14+o(1)\bigr)n(\log_2 n)^2,
\]
raising the leading constant from $1/8$ in Stepaniants's refutation of Conjecture~1.3~\cite[Theorem~1, Eq.~(4)]{Stepaniants2026} (via $m!\ge (m/2)^{m/2}$) to $1/4$.

The factorial bound first exceeds the trivial lower bound $2^n n!$ given by one signed-row-permutation orbit of a single Hadamard matrix at order $64$ along powers of two. Such an orbit has size $2^n n!$ because no two rows of a Hadamard matrix agree up to sign. Stepaniants's matching-indexed refinement gives $H(2m)\ge (2m-\nobreak1)!!\,H(m)^2$, where $(2m-\nobreak1)!!=(2m)!/(2^m m!)$ counts perfect matchings of the $2m$ labelled row positions~\cite[\mbox{Lemma~1, Eq.~(2)}]{Stepaniants2026}; since $2j-1\ge j$ for $1\le j\le m$, it implies the factorial bound.

Is $\log H(n)\ge c\,n^2/\log n$ for some $c>0$ at infinitely many orders $n\ge2$ with $H(n)>0$?

\section*{Formal verification}
\phantomsection\label{sec:formal-verification}

On 2026-12-07, the deposited package built and replayed with Lean 4.36.0, the independent checker nanoda accepted its roots, and the proofs used only Classical.choice, Quot.sound and propext. The package formalizes every numbered result of Sections~\ref{sec:lattice-points}--\ref{sec:listing} except Remarks~\ref{rem:ball-comparison}, \ref{rem:multiscale-constant}, and~\ref{rem:partial-hadamard-literature}, together with the existence direction of Theorem~1.1 of~\cite{LetwinReisRothvoss2026} used in Proposition~\ref{prop:ball-binomial-count} and the four counting applications of Section~\ref{subsec:butson}. The proof of Lemma~\ref{lem:good-extension-count} uses checked forms of the full-torus Fourier identity and the folded Voronoi real-part identity. Taking Davis's Theorem~1.1 and Corollary~4.1~\cite{Davis2026} as premises, it also proves the change of normalization to $t\times n$ matrices in Remark~\ref{rem:partial-hadamard-literature}. For Section~\ref{sec:listing}, separate checked results cover the row-scan visitation and prefix-preservation invariants, the certified pivot plan, and the concrete time polynomial $P_{\mathrm{time}}$ in clause~(6) of Theorem~\ref{thm:listing}. Remark~\ref{rem:multiscale-constant}'s explicit constant $79\,386$ and the paper's numerical crossovers are checked by rational interval arithmetic. The rest of those three remarks, the remaining unnumbered domain extensions and comparisons, the sharper constants noted below, and Section~\ref{sec:open-question}'s doubling calculation carry written proofs or cite results from the literature.

Several checked proofs take a different route from print. In Section~\ref{sec:lattice-points}, Lean proves the density theorem directly and uses Pr\'ekopa--Leindler~\cite[\mbox{Eq.~(1.2)}]{BrascampLieb1976} for subgaussianity. In Section~\ref{sec:gram-counts}, Lean imports a proof~\cite{LeanEvalReverseMinkowski2026} of the reverse Minkowski theorem~\cite{LeanEvalReverseMinkowskiStatement2026}, pads rectangular matrices to square ones, and in Theorem~\ref{thm:hadamard-multiscale-count} counts short vectors by Gaussian mass and translates by a periodized truncated Gaussian. In Section~\ref{sec:sharpness}, Lean proves Proposition~\ref{prop:gram-sharpness-block}(1) with $c_0=(\log 2)/48$ (against $1/2$ in print) and proves Lemmas~\ref{lem:good-extension-count}--\ref{lem:stopped-process-survival} via an even convex extension of $-\log\cos$, Pr\'ekopa--Leindler, and outer grid boxes (with $n\ge10^{32}$, $c_*=10^{-19}$, $C_{\mathrm{ext}}=1/2$; the written proofs give sharper moment factors $17/8$, $35/23$ and a sharper floor-height estimate for Theorem~\ref{thm:partial-hadamard-count}(2)). In Section~\ref{sec:listing}, Lean proves all six clauses of Theorem~\ref{thm:listing} via a metered refinement on the stated machine. The supplement gives the statement map, proof routes, polynomial bounds, direct-scan comparison, and replay records.
See Palomar's \href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-08-000065&version=1}{counting} and \href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-08-000036&version=1}{listing} records.

\section*{Availability}
\phantomsection\label{sec:availability}

The deposit at \href{https://doi.org/\PaperDOI}{\PaperDOI} (\PaperDate) holds the PDF and supplement (TeX source, Lean proofs, claim map, replay records, and finite checks, listed in the archive manifest), with guides to the print-to-Lean map and verification steps.

\section*{Use of generative AI}
Generative AI tools assisted with the mathematics, proofs, programs and text. The author is responsible for all content.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}

%% file: publication-style.tex
\usepackage{iftex}
\iftutex
  \usepackage{lmodern}
  \usepackage{unicode-math}
\else
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \usepackage{amssymb}
  \input{glyphtounicode}\pdfgentounicode=1
  \pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=-1
\fi
\usepackage{array,booktabs,url}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\makeatletter
\def\@textbottom{\vskip\z@\@plus.5\linespacing}

\def\section{\@startsection{section}{1}%
  \z@{1.5\linespacing\@plus.5\linespacing}{.75\linespacing}%
  {\normalfont\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{\linespacing\@plus.5\linespacing}{-.5em}%
  {\normalfont\bfseries}}
\def\thm@space@setup{%
  \thm@preskip=.7\baselineskip\@plus.2\baselineskip\@minus.2\baselineskip
  \thm@postskip=\thm@preskip}

\newcommand{\proofstep}[1]{\par
  \addvspace{.5\linespacing\@plus.7\linespacing}%
  \noindent{\normalfont\bfseries #1.}\hskip5\p@\@plus\p@\@minus\p@
  \ignorespaces}

\AtBeginDocument{\let\house@label\label \def\label#1#{\house@labeli{#1}}}
\def\house@labeli#1#2{\house@label#1{#2}\ifvmode\nobreak\fi}

\let\house@makecol\@makecol
\def\@makecol{\ifvoid\footins\else
  \dimen@\dp\@cclv \setbox\@cclv\vbox{\unvbox\@cclv\kern-\dimen@}\fi
  \house@makecol}

\let\house@mmeasure\mmeasure@
\def\mmeasure@#1{\house@mmeasure{#1}\global\dt@ptrue}

\AtBeginDocument{\let\glb@currsize\relax}

\def\@cite#1#2{{\@citestyle[\citeform{#1}\if@tempswa,~#2\fi]}}

\def\@settitle{\begin{center}\baselineskip14\p@\relax
  \bfseries\@title\end{center}}
\let\house@maketitle\maketitle
\def\maketitle{\edef\shorttitle{\expandafter\expandafter\expandafter
  \unexpanded\expandafter\expandafter\expandafter{\shorttitle}}%
  \house@maketitle}
\makeatother

\allowdisplaybreaks

%% file: metadata.tex
\newcommand{\PaperTitle}{An upper bound of \texorpdfstring{$\exp(O(n^2/\log n))$}{exp(O(n²/log n))}\texorpdfstring{\\}{ }on the number of Hadamard matrices}
\newcommand{\ShortPaperTitle}{An upper bound on the number of Hadamard matrices}

\newcommand{\PaperAuthor}{Benedek Blackthorn}
\newcommand{\PaperEmpty}{}
\newcommand{\PaperDOI}{10.5281/zenodo.24952985}
\newcommand{\PaperORCID}{0009-0004-3906-2919}
\newcommand{\ReleaseVersion}{1.1.0}
\newcommand{\PaperAuthorNote}{Independent researcher.
  ORCID \href{https://orcid.org/\PaperORCID}{\PaperORCID}.
  Version \ReleaseVersion.
  \ifx\PaperDOI\PaperEmpty\else DOI \href{https://doi.org/\PaperDOI}{\PaperDOI}.\fi}
\newcommand{\PaperDate}{7 December 2026}
\newcommand{\PaperKeywords}{Hadamard matrix, integer Gram matrix, Butson Hadamard matrix, reverse Minkowski theorem, Harder--Narasimhan filtration, exact enumeration}